\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\usepackage{xcolor}
\hypersetup{pdftitle={When Verifiers Fail Together: Cost-Optimal Certification under Arbitrary Dependence}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\U}{\mathcal U_\varepsilon}
\newcommand{\A}{\mathcal A}
\newcommand{\X}{\mathcal X}
\newcommand{\D}{\mathrm{D}}
\newcommand{\kl}{\operatorname{kl}}
\newcommand{\Bin}{\operatorname{Bin}}

\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathbf 1}
\DeclareMathOperator{\osc}{osc}

\setlist{nosep}
\title{When Verifiers Fail Together: Cost-Optimal Certification under Arbitrary Dependence}
\author{Thibault Mansuy\\
\small Independent researcher}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{center}
\small\textcolor{gray}{AI-assisted research preprint. No independent human peer review.}
\end{center}
\begin{abstract}
When multiple verifiers share correlated failure modes, redundancy alone does not guarantee reliability. We develop a mathematical framework for certifying simultaneous-failure risk under arbitrary dependence while minimizing verification costs. A finite linear program yields sharp risk bounds from partial observations, and a minimax information criterion characterizes the optimal asymptotic information rate, yielding first-order asymptotically cost-optimal sequential verification procedures as the false-certification level tends to zero. For homogeneous independent reference laws and unrestricted unsafe alternatives, we establish a limiting saddle point supported on at most two consecutive group sizes. We further derive quantitative finite-population convergence bounds and extend the framework to heterogeneous verifier populations.

Beyond initial certification, we address the continuous maintenance of guarantees when reliability changes over time. Under explicit conditional-risk and drift assumptions, we construct rolling certification tests, globally budgeted renewal procedures, and adaptive audit policies. Exact finite examples establish that adaptive verifier selection can improve certification availability under hard cost constraints. In a restricted asymptotic regime, rolling certification achieves an ideal cost-rate ratio of $4/9$ relative to optimized disjoint audits, without implying equivalent savings under a fixed global error budget.

We evaluate the framework on recorded outcomes from JudgeBench, RewardBench, MMLU-ProX, and SWE-bench Verified, complemented by controlled experiments and a prospective local language-model pilot. Results illustrate both potential benefits and important limitations, including negative empirical findings. Selected mathematical results are supported by 210 machine-checked Lean declarations, and an accompanying Python implementation, CorVerify, provides computational tools and exact certificate verification. The framework establishes guarantees for population-level failure risk rather than individual-answer correctness. Independent scientific review and prospective deployment validation remain necessary.
\end{abstract}

\section{Introduction}

When redundant agents evaluate a common case, agreement is often taken as evidence of reliability. An independence assumption would turn marginal error probabilities into a product, but correlated failure can invalidate that calculation by orders of magnitude. This concern has direct relevance to model ensembles: empirical research documents correlated errors across large language models, including different providers and architectures \cite{kim}. In settings such as scientific review, automated assessment or software verification, a panel may be governed by a rule that escalates the case when any verifier detects a problem. The probability of simultaneous failure is then a meaningful system-level quantity, conditional on the specified validation population.

The question here is not simply to estimate that probability by repeatedly evaluating the whole panel. Instead, we ask which partial observations can certify a threshold, how much information they yield per unit cost, and how to construct a sequential certificate with a uniform false-certification guarantee. The unsafe class contains arbitrary dependencies, including shared failure modes. Ground-truth labels are required on the validation cases.

\paragraph{Relation to prior work.}
Sharp linear-programming bounds for system reliability from component marginals are established \cite{song}. Cost-minimizing component test plans for system reliability have also been studied \cite{altinel}. In a different observation model, optimal pooled-testing designs may allocate observations across multiple group sizes \cite{huang}. Those results concern component testing or pooled prevalence estimation, rather than the simultaneous-failure event under an unrestricted unsafe joint law with observed subset patterns. The finite marginal geometry and its local relaxations are classical \cite{wainwright}. Growth-optimal e-values and optional continuation are established in safe testing \cite{safe}; sequential experiment selection and cost-sensitive asymptotic optimality have extensive antecedents in controlled sensing \cite{chernoff,nitinawarat,nitinawaratcost}. Our finite-model results specialize these tools to a common latent failure vector and an explicit contaminated simplex. The candidate distinctive results are the homogeneous asymptotic saddle point and consecutive-size structure (Section~\ref{sec:hom}), its stringent-risk expansion, explicit finite-population comparison and the sharpened multitype convergence bound, the multitype structural obstruction and certified mixing examples (Section~\ref{sec:hetero}), and the identification obstruction for the specified local relaxation (Section~\ref{sec:scale}). We make no priority claim for the general LP, convex perspective, e-value or information-theoretic methods. The adaptive-tree recursion in Section~\ref{sec:adaptivebudget} is an application of established rectangular robust dynamic programming \cite{iyengar,nilim}; the exact finite audit and budget construction specializes that machinery to simultaneous-failure certification. We do not claim priority for robust Bellman recursion, Pareto pruning or augmented budget states. Further literature and independent proof review are required.

\paragraph{Roadmap.}
Part~\ref{part:static} establishes the finite identification and information problems, constructs sequential evidence, and develops the structure of optimal homogeneous and heterogeneous observation designs. It ends with exact numerical certificates and exploratory comparisons on recorded benchmark outcomes. Part~\ref{part:dynamic} addresses uncertain and changing risk, the lifetime of a certificate and the allocation of a common error budget, then compares snapshot, rolling and adaptive maintenance policies. The concluding sections distinguish the mathematical guarantees from empirical findings. Appendix~\ref{sec:live-pilot} reports the negative prospective local LLM pilot, and Appendix~\ref{sec:lean} records the precise machine-checked scope. The full computational evidence and proof audit accompany the manuscript.

\clearpage
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\part{Identification, information rates and optimal verification designs}\label{part:static}

\section{Model and sharp identification}\label{sec:model}

Let $\X=\{0,1\}^n$ and $X\in\X$ be the vector of binary verifier failures on a fresh truth-labelled case. A one denotes failure under a fixed protocol, which may include abstention according to the predeclared loss. The target risk of law $P$ is
\[
 r(P)=P(\one),\qquad \one=(1,\ldots,1).
\]
We aim to certify $r(P)<\varepsilon$ for $0<\varepsilon<1$ while controlling false certification at level $\alpha$. The unsafe class is exactly
\begin{equation}\label{eq:null}
 \U=\{Q\in\Delta(\X):Q(\one)\ge\varepsilon\}
    =\varepsilon\delta_{\one}+(1-\varepsilon)\Delta(\X).
\end{equation}
There is a finite, nonempty experiment menu $\A$. Action $a$ costs $c_a>0$ and reports $y\in\mathcal Y_a$ through a known stochastic kernel $K_a(y\mid x)$; $P_a=K_aP$ is its observable law. Deterministic subsets and coarsenings are special cases. In a randomized count experiment the sampling of indices is part of the kernel. Outcomes impossible for every $x$ are removed from $\mathcal Y_a$. We assume a common latent-vector law regardless of which action is sampled; actions are selected before seeing the fresh case. Costs do not depend on outcomes. No inter-verifier independence is assumed except in the specific reference models of Sections~\ref{sec:hom}--\ref{sec:hetero}.

\begin{proposition}[Sharp compatible risk]\label{prop:identify}
Given all observable profiles $p=(p_a)_{a\in\A}$, consistent with at least one full law, the largest compatible risk is
\[
 R(p)=\max_{q\ge0,\ \sum_x q_x=1}
 \left\{q_{\one}:\sum_x K_a(y\mid x)q_x=p_a(y)\ \forall a,y\right\}.
\]
This is attained. Its dual is the infimum of $b+\sum_{a,y}u_{a,y}p_a(y)$ over real $b,u$ satisfying
\[
 b+\sum_{a,y}u_{a,y}K_a(y\mid x)\ge\ind_{\{x=\one\}}
 \quad(x\in\X).
\]
A certificate against every unsafe law is observationally possible only if $R(p)<\varepsilon$. If $R(p)\ge\varepsilon$, any level-$\alpha$ certification procedure using these experiments certifies with probability at most $\alpha$ under a fixed iid law with profiles $p$.
\end{proposition}
\begin{proof}
Compactness and LP strong duality give sharpness and the dual. If $R(p)\ge\varepsilon$, an unsafe maximizer has identical observable distributions for every action. For iid fresh cases, even adaptive experiments see the same history distribution by induction, including internal randomization. Thus the unsafe guarantee holds under every observationally equivalent iid law. The constructive positive result for $R(p)<\varepsilon$ follows from Theorem~\ref{thm:adapt}.
\end{proof}

For example, consider a reference of four independent fair binary failures. A uniformly sampled pair has count distribution $(1/4,1/2,1/4)$. If $S=\sum X_i$, this law imposes $\E S=2$ and $\E[S(S-1)]=3$. Because $(S-1)(S-2)\ge6\ind_{\{S=4\}}$ and its expectation is one, the largest compatible risk is at most $1/6$. Equality holds for the count law on $S=1,2,4$ with masses $1/3,1/2,1/6$, choosing uniformly within each orbit. Thus the whole pair-count distribution can identify a target $\varepsilon=1/5$, even though pair unanimity alone is $1/4$.

\section{Information per unit cost}\label{sec:info}

Use natural logarithms and the extended KL divergence $\D(P\Vert Q)$. For a fixed oracle profile $P$, the optimal information rate is
\begin{equation}\label{eq:I}
 I(P,\varepsilon)=\max_{\pi\in\Delta(\A)}
    \min_{Q\in\U}\frac{\sum_a\pi_a\D(P_a\Vert Q_a)}{\sum_a\pi_a c_a}.
\end{equation}
Here $\pi$ denotes action frequencies, not cost fractions. Put $c(\pi)=\sum_a\pi_a c_a$ and write $v_a=\pi_ac_a/c(\pi)$ for cost shares.

\begin{theorem}[Dual value and identifiability]\label{thm:minimax}
The optima in \eqref{eq:I} are attained, and
\begin{equation}\label{eq:dual}
 I=\min_{Q\in\U}\max_{a\in\A}\frac{\D(P_a\Vert Q_a)}{c_a}.
\end{equation}
Moreover $I>0$ if and only if $R((P_a))<\varepsilon$.
\end{theorem}
\begin{proof}
The change of variables to $v$ gives a function linear in $v$, convex and lower semicontinuous in $Q$. To avoid extended-value subtleties, restrict $Q$ first to $(1-\gamma)\U+\gamma Q_0$ with $Q_0\in\U$ full support on $\X$. The continuous convex minimax theorem gives equality for $\gamma>0$. Smoothing any $Q$ raises each finite KL by at most $-\log(1-\gamma)$; on the divided scale this is at most $-\log(1-\gamma)/c_{\min}$. Hence the smoothed max--min and min--max differ from their unsmoothed versions by at most this vanishing number (zero weights contribute zero). Compactness and lower semicontinuity give a minimizing $Q$ for the right side. The infimum over strictly positive feasible $Q$ of the continuous affine functions of $v$ equals the original inner value by smoothing, so it is upper semicontinuous in $v$ and attains its maximum. The zero criterion follows from equality, nonnegativity and the fact that KL vanishes precisely at equality of distributions. Finiteness also follows from the admissible candidate $\varepsilon\delta_{\one}+(1-\varepsilon)P$.
\end{proof}

\section{Anytime-valid sequential evidence}\label{sec:seq}

At time $t$ a predictable policy $\pi_t$ is chosen from the past filtration, then $a_t\sim\pi_t$ and the kernel returns $Y_t$ on the fresh case. For nonnegative predictable factors $e_{t,a}(y)$, require
\begin{equation}\label{eq:valid}
 \sup_{Q\in\U}\sum_{a,y}\pi_{t,a}Q_a(y)e_{t,a}(y)\le1.
\end{equation}
The wealth $M_t=\prod_{s\le t}e_{s,a_s}(Y_s)$, $M_0=1$, is a nonnegative supermartingale under the unsafe class, including changing conditional full-vector laws $Q_t\in\U$ that do not depend on the sampled action given the past. Conditional expectation and optional stopping at a truncated first crossing give
\begin{equation}\label{eq:alpha}
 \Pp_{\rm unsafe}\{\exists t:M_t\ge\alpha^{-1}\}\le\alpha.
\end{equation}
This is the standard e-process argument \cite{safe}. No assumption about the correctness of a training forecast is needed for validity.

\begin{proposition}[Exact normalization]\label{prop:norm}
For arbitrary candidate raw factors $\rho_a(y)\ge0$ and distribution $\pi$, define
\[
 f(x)=\sum_{a,y}\pi_a K_a(y\mid x)\rho_a(y),\qquad
 Z=\varepsilon f(\one)+(1-\varepsilon)\max_{x\in\X}f(x).
\]
If $0<Z\le\overline Z$, then $e_a(y)=\rho_a(y)/\overline Z$ satisfies \eqref{eq:valid}.
\end{proposition}
\begin{proof}
By \eqref{eq:null}, the supremum of the unnormalized expectation is exactly $Z$. Division by $\overline Z$ gives the claim.
\end{proof}
For instance $\rho_a=R_a/V_a$ with an arbitrary forecast $R_a$ and strictly positive candidate marginal $V_a$ allows a numerical optimizer to propose factors that can be checked independently. Rational kernels and raw factors yield rational normalization, or a certified upper bound may be used. Uncertified floating-point maximization is not enough for a strict guarantee.

\begin{proposition}[Log-optimal score]\label{prop:log}
For fixed $\pi$ and arbitrary forecast profiles $R_a$, the maximum expected log score subject to \eqref{eq:valid} equals $\min_{Q\in\U}\sum_a\pi_a\D(R_a\Vert Q_a)$, achieved by the reverse projection ratio on the forecast support and zero elsewhere.
\end{proposition}
\begin{proof}
A minimizer $Q^*$ exists by compactness, and its marginals are positive on the used forecast supports because a full-support unsafe candidate has finite objective. The directional derivative toward any $Q\in\U$ is
\[
 1-\sum_{a,y:R_a(y)>0}\pi_aQ_a(y)R_a(y)/Q^*_a(y)\ge0.
\]
Thus $e_a=R_a/Q^*_a$ on the support and zero elsewhere is feasible (unused actions may have factor one). For any feasible factors Jensen's inequality, applied under the joint forecast on $(a,y)$, gives
\[
 \sum_{a,y}\pi_aR_a(y)\log e_a(y)
 \le\sum_a\pi_a\D(R_a\Vert Q^*_a)+
    \log\sum_{a,y}\pi_aQ^*_a(y)e_a(y).
\]
The last logarithm is nonpositive, including the case of vanishing factors via the extended logarithm. The ratio attains equality. This is the growth-optimal testing principle in this finite convex setting \cite{safe}.
\end{proof}

\begin{theorem}[Oracle cost bounds]\label{thm:cost}
Let fresh cases be iid with law $P$, and $I>0$. Any procedure certifying almost surely under $P$ and having probability at most $\alpha$ of certification under every unsafe iid law has expected total action cost at least $\log(1/\alpha)/I$. With known $P$, an optimal fixed randomized policy and its projected factors certify almost surely at expected cost at most $(\log(1/\alpha)+b)/I$, where $b$ is the maximum log score on the used true support.
\end{theorem}
\begin{proof}
Let $Q^\dagger$ attain \eqref{eq:dual}. For the lower bound compare the laws of stopped histories at the certification time $\tau$ truncated at $N$. The conditional action laws cancel in the KL chain rule; each observation costs $c_a$ and contributes $\D(P_a\Vert Q^\dagger_a)\le Ic_a$. The stopped-history KL is thus at most $I\E_P C_{\tau\wedge N}$. Data processing onto certification by $N$ gives a binary divergence with first parameter tending to one and second at most $\alpha$. Its lower limit is at least $\log(1/\alpha)$. Monotone convergence gives the lower bound. For the upper bound put $L=\log(1/\alpha)$ and use an optimal oracle policy. The iid log increments are bounded on their true support with mean $d=Ic(\pi)>0$. The stopped log wealth at $\tau\wedge N$ is at most $L+b$. The stopped-sum identity implies $d\E[\tau\wedge N]\le L+b$, so $\tau$ is finite almost surely and $\E C_\tau=c(\pi)\E\tau\le (L+b)/I$.
\end{proof}

\subsection{Unknown profiles}
\begin{theorem}[Adaptive asymptotic efficiency]\label{thm:adapt}
For a fixed finite menu, a single predictable procedure independent of $P$ (and independent of $\alpha$ except for its stopping threshold) satisfies \eqref{eq:alpha}. For every iid $P$ with $I(P,\varepsilon)>0$ it satisfies
\[
 \frac{C_{\tau_\alpha}}{\log(1/\alpha)}
 \longrightarrow \frac1{I(P,\varepsilon)}
 \quad\text{almost surely and in }L^1,
 \qquad \alpha\downarrow0.
\]
No full-support assumption on $P$ is needed.
\end{theorem}
\begin{proof}
At perfect-square times cycle through the actions, take factor one, and use only these forced observations to form empirical forecasts $R_{t,a}$. At other times take $B_t=\log(t+1)$ and choose a feasible design maximizing its forecast expected log score per cost under the box $e^{-B_t}\le e_a(y)\le e^{B_t}$. A maximizer exists by compactness; for each pilot history choose a deterministic maximizer. The box and feasibility constraints are finite (the null simplex vertices suffice). The factors are predictable, hence valid.

Let $\eta_t=\max_a\|R_{t,a}-P_a\|_1$. Each action has order $\sqrt t$ forced observations. Coordinatewise Hoeffding bounds and a union bound give, for every fixed $\delta>0$ and sufficiently large $t$,
\[
 \Pp(B_t\eta_t/c_{\min}>\delta)\le
 K\exp\{-k\sqrt t/\log^2(t+1)\}
\]
for positive constants $K,k$. Thus $B_t\eta_t\to0$ almost surely. Uniformly in the clipped designs the forecast objective differs from the true objective by at most $B_t\eta_t/c_{\min}$. Any oracle optimal score can be approximated in true log growth by mixing it with the constant factor one, so the oracle optimum within expanding boxes tends to $I$. At nonexploration times the actual conditional log-growth per expected cost consequently tends to $I$ almost surely and never exceeds $I$.

Write $G_t=\log M_t$, $d_t=\E[\log e_{t,a_t}(Y_t)\mid\mathcal F_{t-1}]$, and $k_t=\E[c_{a_t}\mid\mathcal F_{t-1}]$. Martingale differences for $G_t-\sum_{s\le t}d_s$ are bounded by $2B_t$, and those for $C_t-\sum_{s\le t}k_s$ by $c_{\max}$. Their second moments divided by $t^2$ are summable, so the martingale strong law and Kronecker's lemma give both errors as $o(t)$ almost surely. There are only $O(\sqrt t)$ exploration rounds, and $c_{\min}\le k_t\le c_{\max}$. Thus $G_t/C_t\to I$. For $L=\log(1/\alpha)$ the crossing time $\tau_L$ is finite, diverges, and is $O(L)$ almost surely. At crossing $L\le G_{\tau_L}\le L+B_{\tau_L}$; the overshoot is $o(L)$. This proves almost-sure efficiency.

For mean convergence, use the displayed concentration bound simultaneously for $\lceil\sqrt t\rceil\le s\le t$ with $\delta=I/8$. Except on an event of probability at most $K't\exp\{-k't^{1/4}/\log^2(t+1)\}$, the conditional growth on every such nonexploration round is at least $Ic_{\min}/2$ for all sufficiently large $t$. Earlier rounds can contribute at worst $-O(\sqrt t\log(t+1))$; exploration scores are one. Hence $\sum_{s\le t}d_s\ge Ic_{\min}t/4$ on that event for large $t$. Azuma--Hoeffding yields a constant $c>0$ and a bound
\[
 \Pp(G_t<ct)\le g(t):=
 K't e^{-k't^{1/4}/\log^2(t+1)}+e^{-k''t/\log^2(t+1)}.
\]
In particular $\sum_t t g(t)<\infty$. For $t\ge L/c$, $\Pp(\tau_L>t)\le g(t)$ once $t$ is sufficiently large. Tail summation gives $\E[\tau_L^2]=O(L^2)$ uniformly for $L\ge1$. Since $C_{\tau_L}\le c_{\max}\tau_L$, the normalized costs are uniformly integrable. Almost-sure convergence implies $L^1$ convergence. Theorem~\ref{thm:cost} shows first-order optimality.
\end{proof}

The theorem is an existence result for a fixed finite menu. It does not assert efficient learning when the number of labelled experiments grows exponentially, or validity after biased selection of validation cases.

\section{Convex designs and exact count compression}\label{sec:scale}

\subsection{Cost-normalized score optimization}
\begin{proposition}[Perspective formulation]\label{prop:convex}
The joint optimization of expected log score per cost under the oracle profile is equivalent to the convex optimization problem (maximize a concave function)
\begin{align}
 \max_{w,z}\quad &\sum_{a,y} w_aP_a(y)\log(z_{a,y}/w_a)\label{eq:persp}\\
 \text{subject to}\quad &
 w_a,z_{a,y}\ge0,\qquad \sum_a c_aw_a=1,\notag\\
 &\sum_{a,y}\big[\varepsilon K_a(y\mid\one)
 +(1-\varepsilon) K_a(y\mid x)\big]z_{a,y}
 \le\sum_a w_a \quad (x\in\X).\notag
\end{align}
Its value is $I$. Adding a log box $|\log e_a(y)|\le B$ is equivalent to linear bounds $e^{-B}w_a\le z_{a,y}\le e^Bw_a$.
\end{proposition}
\begin{proof}
Set $w_a=\pi_a/c(\pi)$ and $z_{a,y}=w_ae_a(y)$. The constraints follow from the null simplex. The objective is a sum of concave logarithm perspectives. At $w_a=0$, the closed perspective contributes zero: deleting the corresponding $z$ only helps feasibility. Invert with $\pi=w/\sum w$ and $e=z/w$ on used actions. The log-optimality result gives equality to $I$.
\end{proof}
There can be exponentially many validity inequalities. Separation is a maximization over binary patterns; with local actions and deterministic observations it is maximization of a sum of local potentials. Exact graphical-model elimination or certified upper bounds are possible in structured settings \cite{wainwright}. No general polynomial-time claim is made.

\subsection{Exact type-count reduction}
Partition the panel into $d$ types of sizes $n_i$. An action signature $k=(k_i)$ selects $k_i$ indices uniformly without replacement in each type independently and records the error counts $j=(j_i)$. Conditional on full type counts $s=(s_i)$,
\begin{equation}\label{eq:hyper}
 H_k(j\mid s)=\prod_{i=1}^d
 \frac{\binom{s_i}{j_i}\binom{n_i-s_i}{k_i-j_i}}{\binom{n_i}{k_i}}.
\end{equation}
The binomial coefficient is zero outside its natural range. This identity reflects random sampling, not independence of errors. Every distribution on count vectors is realizable by choosing uniform patterns in the relevant count orbits. Thus all possible unsafe observable laws for these experiments are exactly
\begin{equation}\label{eq:countnull}
 Q_k(j)=\varepsilon\ind_{\{j=k\}}+(1-\varepsilon)\sum_s\lambda_s H_k(j\mid s),
 \quad\lambda\in\Delta\left(\prod_i\{0,\ldots,n_i\}\right).
\end{equation}
Replace $x$ with $s$ and $K_a$ with $H_k$ in \eqref{eq:persp} and Proposition~\ref{prop:norm}. The number of constraints is now $D_0=\prod_i(n_i+1)$ rather than $2^n$. Checking a prepared score by direct arithmetic takes $O(D_0\sum_k\prod_i(k_i+1))$ operations once the kernels are available. For fixed $d$ and bounded query sizes this is polynomial in population sizes as opposed to their logarithms; we make no bit-complexity or worst-case optimization guarantee.

If the reference is invariant within types and all labelled subsets of each allowed signature have equal cost, the compressed optimal value also equals the unrestricted labelled-design value. Indeed, the inner minimum is a concave function of cost shares, so averaging over type permutations does not reduce its maximum. For the resulting symmetric allocation, averaging $Q$ cannot raise the objective, by KL convexity. Symmetric observable bit laws are uniform within count orbits; their KL equals the count-law KL. This argument requires symmetry of the reference for equality to the labelled optimum; the compressed design itself is valid for any reference.

\subsection{Numerically proposed, exactly checked}
For any explicit candidate $V\in\U$ we have $I\le\max_k\D(P_k\Vert V_k)/c(k)$. Given any policy, normalize the raw ratios $P_k/V_k$ (with a positive floor if desired) using Proposition~\ref{prop:norm}. The achieved expected log rate lower-bounds $I$. Both bounds are checkable without trusting the optimizer.

For a fixed strictly positive candidate and unmodified ratios $\rho_k$, put
\[
 D_k=\D(P_k\Vert V_k),\quad
 g_{s,k}=\varepsilon\rho_k(k)+(1-\varepsilon)\sum_j H_k(j\mid s)\rho_k(j)-1.
\]
With $w_k=\pi_k/c(\pi)$ and $W=\sum w_k$, the normalization is $Z=1+\max_s\sum_k w_kg_{s,k}/W$. Since $\log Z\le Z-1$, a useful policy proposal is the LP
\[
 \max_{w,t}\sum_k w_kD_k-t,\quad
 w,t\ge0,\quad \sum_k c(k)w_k=1,\quad
 \sum_k w_kg_{s,k}\le t\ \forall s.
\]
Its objective is a lower bound for the normalized expected log rate. At an exact saddle with finite ratios on the reference support (define ratios to be zero off the support), Proposition~\ref{prop:log} gives $Z=1$ and this construction attains the value. In practice the candidate search adds high-score count states to a small support grid, proposes a residual distribution and a randomized policy, converts both to rational probabilities, and independently checks the finite inequalities and logarithm intervals. The search is heuristic; the verified gap is not.

\subsection{Failure of a local-consistency relaxation}
\begin{theorem}[High local order need not identify risk]\label{thm:local}
Let $P$ be uniform on $n$-bit vectors with exactly $s$ failures, $2\le s<n$. Full uniform pair counts identify risk zero. Nevertheless, for any $2\le K\le s$ and
$0<\varepsilon\le\binom{s}{K}/\binom{n}{K}$, a relaxation of the unsafe residual set using only nonnegative normalized marginals on regions of size at most $K$ and consistency on overlaps admits a pseudolaw with every singleton and pair profile equal to its reference profile.
\end{theorem}
\begin{proof}
If $T$ is the total count, a uniformly sampled pair count $J$ determines $\E T=n\E J/2$ and $\E T(T-1)=n(n-1)\Pp(J=2)$. Under the reference these are $s$ and $s(s-1)$; any compatible law has $\E(T-s)^2=0$, hence $T=s$ almost surely. For each region $B$ of size at most $K$, let
\[
 R_B=(P_B-\varepsilon\delta_{\one_B})/(1-\varepsilon).
\]
Because $P_B(\one_B)=\binom{s}{|B|}/\binom{n}{|B|}\ge\binom{s}{K}/\binom{n}{K}$, these are normalized nonnegative marginals. They are consistent on overlaps by linearity. Contaminating them by the all-ones mass reproduces $P_B$ on every such region. This is feasible for the relaxation but cannot be the marginal family of an actual unsafe joint law.
\end{proof}
For $n=100,s=99,\varepsilon=0.05$, the bound equals $(100-K)/100$, so even order 95 fails in this specific relaxation. The true two-query rate is positive by Theorem~\ref{thm:minimax}. This is a geometric limitation of local consistency, not a limitation of physically observing 95 agents. Adding the global moment witness $(T-s)^2/(n-s)^2\ge\ind_{\{T=n\}}$ avoids this particular obstruction.

\section{Homogeneous large-panel structure}\label{sec:hom}

Assume in this section only that the reference law is $P_n=\operatorname{Bern}(p)^{\otimes n}$, $0<p<1$, with every nonempty subset available at unit cost per observed agent. Unsafe laws remain wholly unrestricted in their dependence. Denote the finite value by $I_n$. Set $h=\varepsilon/(1-\varepsilon)$, $L_0=-\log(1-\varepsilon)$ and
\begin{align}
 F_k(r)&=\frac1k\D\big(\Bin(k,p)\Vert
 \varepsilon\delta_k+(1-\varepsilon)\Bin(k,r)\big)\notag\\
 &=\kl(p,r)+\frac{L_0-p^k\log(1+hr^{-k})}{k},\label{eq:F}\\
 F_k'(r)&=\frac1r\left[\frac{r-p}{1-r}
       +\frac{\varepsilon p^k}{\varepsilon+(1-\varepsilon)r^k}\right].
 \label{eq:Fprime}
\end{align}
Both identities follow by isolating the all-ones event in the KL of independent bits under the candidate residual.

\begin{theorem}[Scalar saddle point and consecutive sizes]\label{thm:phase}
For every fixed $p,\varepsilon\in(0,1)$,
\begin{equation}\label{eq:phase}
 V(p,\varepsilon):=\lim_{n\to\infty} I_n
       =\min_{0<r<p}\sup_{k\ge1}F_k(r).
\end{equation}
The limiting optimization admits a policy supported on one or two consecutive group sizes. At a minimizer $r_*$, the active sizes are one or two consecutive positive integers. If two sizes $k,k+1$ are active, optimal cost shares can be chosen to satisfy
\[
 v F_k'(r_*)+(1-v)F_{k+1}'(r_*)=0.
\]
If the two derivatives are nonzero and of opposite signs, no single size attains $V$. For the described limiting-optimal allocation the finite-population information rate lies between $V-C/n$ and $V$ for $n$ at least the largest active size, with a finite explicit constant $C=C(p,\varepsilon)$.
\end{theorem}

\begin{lemma}[Fixed-size projection]\label{lem:fixed}
For $k\ge2$, the optimal limiting fixed-size rate is $F_k(r_k)$, where $r_k\in(0,p)$ is the unique root of
\[
 (r-p)(\varepsilon+(1-\varepsilon)r^k)+\varepsilon p^k(1-r)=0.
\]
For $k=1$ it is zero if $\varepsilon\le p$ and $\kl(p,\varepsilon)$ otherwise.
\end{lemma}
\begin{proof}
For a limiting mixture of Bernoulli residuals, let $a=(1-p)/(1-r)$, $b=p/r$, $d=b-a>0$ and $B_k=b^k\varepsilon/(\varepsilon+(1-\varepsilon)r^k)$. The first variation of the KL per unit cost at the pure residual $r$, evaluated at a candidate residual atom $\theta$, is (up to an irrelevant additive constant)
\begin{equation}\label{eq:phi}
 \phi_k(\theta)=\frac{-(a+d\theta)^k+B_k\theta^k}{k}.
\end{equation}
This follows by differentiating KL with respect to the residual distribution: its coefficients against binomial count probabilities are $-(1-\varepsilon)\Bin(k,p)(j)/(k[\varepsilon\ind_{\{j=k\}}+(1-\varepsilon)\Bin(k,r)(j)])$. The derivative
$\phi'_k(\theta)=B_k\theta^{k-1}-d(a+d\theta)^{k-1}$ changes sign at most once from negative to positive since $\theta/(a+d\theta)$ strictly increases. At $\theta=r$ it is $F'_k(r)$. The displayed root equation has opposite signs at zero and $p$. At every interior root $\phi_k$ is minimized at $r$, and the KL supporting-plane inequality shows global optimality over residual mixtures. Different roots would yield different observed means and hence different profiles, contrary to strict convexity of KL on positive reference support. The finite-$n$ approximation is proved below in Theorem~\ref{thm:phase}. For one bit the observable failure probability of the null ranges over $[\varepsilon,1]$ in every population size.
\end{proof}

\begin{lemma}[Adjacent maximizers]\label{lem:adj}
For every $0<r<p<1$, the positive integer maximizers of $F_k(r)$ comprise one or two consecutive integers.
\end{lemma}
\begin{proof}
Put $A=-\log p$, $B=-\log r$, $q=A/B\in(0,1)$. Extend \eqref{eq:F} to real $t>0$. Let
\[
 v(t)=\log(1+h e^{Bt}),\quad s(v)=1-e^{-v},\quad
 g(t)=e^{-At}v(t),\quad g(0)=L_0.
\]
The excess over $\kl(p,r)$ is $(L_0-g(t))/t$, eventually positive and tending to zero. The sign of $g'$ is that of $s(v)/v-q$, a strictly decreasing function of $v$ with unique zero $v_0>0$. Accordingly $g$ decreases throughout or first rises then decreases; the positive-excess region is an interval $(t_0,\infty)$ on its decreasing branch. Also $g''=B^2 e^{-At}H(v)$, where
\[
 H(v)=q^2v-2q(1-e^{-v})+(1-e^{-v})e^{-v},
 \qquad H'(v)=q^2-(2q+1)e^{-v}+2e^{-2v}.
\]
Here $H(0)=0$, $H'(0)=(1-q)^2>0$, and $H$ diverges to $+\infty$. The quadratic for $H'$ permits only the sign pattern positive, negative, positive as $v$ increases. At $v_0$, $H(v_0)=s(v_0)(e^{-v_0}-q)<0$, because $(1-e^{-v_0})/v_0>e^{-v_0}$. Hence on the decreasing branch of $g$, $H$ changes from negative to positive at most once (possibly it is already positive). The excess derivative has the sign of
$N(t)=g(t)-t g'(t)-L_0$, with $N'(t)=-t g''(t)$. At $t_0$, $N=-t_0g'(t_0)\ge0$ (zero when $t_0=0$), while $N\to-L_0$. Consequently the excess is strictly unimodal on its positive region or strictly decreasing there. All other $t$ have nonpositive excess and cannot maximize over positive integers. The integer maximum is attained since the positive excess tends to zero, and strict unimodality confines ties to adjacent integers.
\end{proof}

\paragraph{Alternative direct proof of Lemma~\ref{lem:adj} (machine-checked).}
The adjacent-maximizer conclusion does not require the full continuous unimodality argument above. Write $T(v)=1-e^{-v}-qv$, so $g'=Be^{-At}T(v(t))$. At a positive zero $v_0$ of $T$, $H(v_0)<0$ since $e^{v_0}>1+v_0$. Whenever $g'(u)<0$ there is such a $v_0<v(u)$, by the intermediate value theorem and $T(v)>0$ for sufficiently small $v>0$. If $H(a_0)\ge0$ and $H(b_0)\le0$ for $v_0<a_0<b_0$, the mean-value theorem on $[0,v_0]$, $[v_0,a_0]$, $[a_0,b_0]$ would give values of $H'$ with signs strictly negative, strictly positive, nonpositive. This is impossible: $H'(v)$ is a convex quadratic in the strictly decreasing variable $e^{-v}$. Thus after $g'(u)<0$, a nonnegative value of $g''$ at a strictly later time cannot be followed by a nonpositive one.

Suppose $0<a<c<b$ and the excess equals the same positive value $M$ at $a,b$, but is at most $M$ at $c$. Applying the mean-value theorem to $g$ on $[0,a]$, $[a,c]$, $[c,b]$ gives $u<v<w$ with
\[
 g'(u)=-M,\qquad g'(v)\ge-M,\qquad g'(w)\le-M.
\]
Applying it again to $g'$ supplies $u<s<v<t<w$ with $g''(s)\ge0$ and $g''(t)\le0$, a contradiction. Consequently the excess at $c$ is strictly larger than $M$. A positive integer witness exists since $g(k)\le e^{-Ak}[\log(1+h)+Bk]\to0$; the upper bound $L_0/k$ for the excess restricts its maximizers to a finite prefix. In particular equal positive integer maxima cannot be separated by another integer. This direct proof, including attainment, is checked in \texttt{HomogeneousPhase.lean}. The original unimodality argument remains relevant to the stringent-risk scaling proof.

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
For any $r$, the full law $\varepsilon\delta_{\one}+(1-\varepsilon)\operatorname{Bern}(r)^{\otimes n}$ is unsafe, giving the upper bound $I_n\le\sup_k F_k(r)$. On compact subintervals of $(0,p]$, the sequence $F_k$ tends uniformly to $\kl(p,r)$ by \eqref{eq:F}. The envelope is continuous and strictly above this tail limit, so its active sizes are locally finite. As $r\downarrow0$, $F_2(r)$ diverges. At $r=p$ every active derivative is positive by \eqref{eq:Fprime}; moving slightly left lowers the envelope by local tail separation. A minimizer $r_*$ is therefore interior. Lemma~\ref{lem:adj} gives the active-size structure. The first-order condition for a finite maximum yields nonnegative cost shares $v_k$ on active sizes with $\sum v_k=1$ and $\sum v_kF'_k(r_*)=0$.

For a single active size $k\ge2$, Lemma~\ref{lem:fixed} gives the requisite tangent minimum. Size one alone cannot be stationary at a positive rate since a zero derivative there implies $F_1=0$. For adjacent active sizes $m,m+1$ with positive shares, use the notation of \eqref{eq:phi} at $r=r_*$. Put
\[
 \lambda=dr=(p-r)/(1-r)\in(0,p),\qquad
 C_k=B_kr^{k-1}/d=\frac{\varepsilon p^k}{\lambda(\varepsilon+(1-\varepsilon)r^k)}.
\]
The derivative balance is $\sum v_k C_k=1$. Define integer variables $X_0,Y_0$ with respective probabilities $\Pp(X_0=k-1)=v_k C_k$ and $\Pp(Y_0=k-1)=v_k$, and $Z_0\mid Y_0\sim\Bin(Y_0,\lambda)$. Then $X_0$ stochastically dominates $Z_0$: since $X_0\ge m-1$ and $Z_0\le m$, it suffices to check
$v_{m+1}C_{m+1}\ge v_{m+1}\lambda^m$. If $C_{m+1}\ge1$ this holds. Otherwise $C_m>1$, and
\[
 \frac{C_{m+1}}{C_m}=p\frac{\varepsilon+(1-\varepsilon)r^m}
 {\varepsilon+(1-\varepsilon)r^{m+1}}>p,
\]
so $C_{m+1}>p>\lambda\ge\lambda^m$. The zero-share cases reduce to a single active size. With $x=\theta/r$, we have $a+d\theta=1-\lambda+\lambda x$ and
\[
 \frac1d\sum_k v_k\phi'_k(\theta)=\E x^{X_0}-\E x^{Z_0}.
\]
By stochastic domination, this is nonpositive for $\theta\le r$ and nonnegative for $\theta\ge r$ (endpoints by continuity). Thus the weighted tangent is globally minimized at the pure residual $r$, so the weighted KL is minimized there over all Bernoulli residual mixtures. At that point its value equals the envelope $V$.

It remains to pass from the mixture calculation to arbitrary finite-population alternatives. For the selected allocation, average an unsafe law over all permutations; convexity ensures that the weighted KL cannot increase. Its residual count $S$ determines each conditional observation through hypergeometric sampling. Denote by $a_{k,j}$ the coefficients in the binomial expansion of \eqref{eq:phi}. If $\phi_{k,n}(S)$ is their expectation under hypergeometric sampling, then
\[
 \phi_{k,n}(S)\ge\phi_k(S/n)-\osc(a_{k,\cdot})\binom{k}{2}/n.
\]
Indeed, sampling indices with and without replacement can be coupled until a collision and the collision probability is bounded by $\binom{k}{2}/n$ (the finite-exchangeability comparison \cite{diaconis}). The KL tangent inequality and global minimum of the weighted polynomial give a lower bound $V-C/n$ for the selected allocation, with $C=\sum v_k\osc(a_{k,\cdot})\binom{k}{2}$. This proves the claimed limit and bound; the same argument applies to the single-size projection in Lemma~\ref{lem:fixed}. If both active derivatives are nonzero, each individual $F_k$ strictly decreases along some direction away from $r_*$, so no active size alone attains $V$. Any other size is already strictly below $V$ at $r_*$. Thus both active sizes are necessary in that case.
\end{proof}

\subsection{Multiplicative finite-population comparison}
The additive coupling bound can be replaced by a particularly simple
multiplicative comparison. Write $(N)_k=N(N-1)\cdots(N-k+1)$ and
$d_{N,k}=(N)_k/N^k$, with $d_{N,0}=1$. For $0\le j\le k\le N$ and $0\le S\le N$,
\begin{equation}\label{eq:multiplicative}
 d_{N,k} H_k(j\mid S)=\binom{k}{j}\frac{(S)_j(N-S)_{k-j}}{N^k}
 \le\Bin(k,S/N)(j).
\end{equation}
This is just the bound $(a)_b\le a^b$ (with the falling factorial zero when $b>a$).
Equivalently, the iid uniform index draws realize sampling without replacement
conditional on their being distinct. Unlike an additive total variation bound,
\eqref{eq:multiplicative} remains informative for very rare observation cells.

\begin{proposition}[Explicit homogeneous finite rate gap]\label{prop:finitegap}
For a finite population of size $N$ and the scalar saddle's allocation of cost
shares $w,1-w$ to sizes $k,k+1$, respectively, let $J_N$ be the worst-case KL
rate attained by that allocation. If $N\ge2(k+1)$, then
\[
 V-\frac{w(k-1)+(1-w)k}{N}\le J_N\le I_N\le V.
\]
All residual count laws, including those with observation cells of zero mass,
are allowed. An alternative sharper finite error term for $N\ge k+1$ is
$-w\log d_{N,k}/k-(1-w)\log d_{N,k+1}/(k+1)$.
\end{proposition}
\begin{proof}
For arbitrary residual count law $\lambda$, take its pushforward under
$S\mapsto S/N$ to define the limiting mixture. With $Q^N_a$ and $Q^\infty_a$
the contaminated observation masses at size $a$, \eqref{eq:multiplicative}
and $d_{N,a}\le1$ imply $Q^\infty_a\ge d_{N,a}Q^N_a$ pointwise.
Consequently
\[
 D(P_a\Vert Q^N_a)\ge D(P_a\Vert Q^\infty_a)+\log d_{N,a}.
\]
If an active finite cell has zero mass, the finite KL is infinite; otherwise
the comparison guarantees positivity of the corresponding limiting cells.
Inactive sizes impose no constraint. The scalar saddle bounds the weighted
limiting rate below by $V$. For $2a\le N$, use
$-\log(1-x)\le2x$ for $0\le x\le1/2$ to obtain
$-\log d_{N,a}\le a(a-1)/N$. This proves the claimed lower bound. The
pure binomial residual at $r_*$ is feasible also for every finite panel and
induces exactly the same binomial count marginal at every available size:
$\sum_S\Bin(N,r_*)(S)H_a(j\mid S)=\Bin(a,r_*)(j)$.
It gives the upper bound against every randomized size design.
\end{proof}

The statement also holds for the full labelled independent-reference panel
with equal costs by the symmetry reduction in Section~\ref{sec:scale}.
In \texttt{FinitePanel.lean} the finite count-game value is defined directly
as the supremum of attainable uniform real lower guarantees over every finite
randomized size allocation, using the extended KL convention. Lean proves
\eqref{eq:multiplicative}, the exact hypergeometric formula, binomial count
projection, the two-sided sandwich and the actual convergence of this value
to the minimum scalar envelope. The finite labelled symmetry interpretation
is still a prose argument. The constant above may be loose for small $N$; it
does not show that the limiting pair exactly optimizes every finite panel.

\begin{corollary}[Stringent-risk scaling]\label{cor:small}
For fixed $p\in(0,1)$, let $\varepsilon\downarrow0$ after taking the population limit. With $A=\log(1/p)$ and $L=\log(1/\varepsilon)$,
\[
 V(p,\varepsilon)\sim\frac{\varepsilon A}{L},\qquad
 k_{\rm act}=\frac{L+\log L+\log\log L}{A}+O(1)
\]
for every active optimal size.
\end{corollary}
\begin{proof}
At $r=p$, $F_k(p)\le L_0/k$. The inequality $\log(1+x)\ge x-x^2/2$ and $L_0\le h$ also give $F_k(p)\le h^2/(2kp^k)$. For any fixed $\delta\in(0,1)$, this is $O(\varepsilon^{1+\delta})$ for $k\le(1-\delta)L/A$; for larger $k$ use $L_0/k\le(1+o(1))\varepsilon A/((1-\delta)L)$. Conversely take $k=\lceil(1+\delta)L/A\rceil$. Under every unsafe residual mixture the group unanimity probability is at least $\varepsilon$, whereas $p^k\le\varepsilon^{1+\delta}$. Data processing for the all-ones indicator bounds the fixed-size rate below by $\kl(p^k,\varepsilon)/k\sim\varepsilon A/((1+\delta)L)$. (The same inequality holds for the finite counts.) Letting $\delta\to0$ proves the leading rate.

At the saddle, the weighted value against $r=p$ is at least $V$, so some active size satisfies $F_k(p)\ge V$. The preceding bounds force that size to have $k\sim L/A$; all active sizes differ by at most one. From \eqref{eq:Fprime} and the derivative balance,
\[
 \frac{p-r_*}{1-r_*}=\sum v_k
 \frac{\varepsilon p^k}{\varepsilon+(1-\varepsilon)r_*^k}
 \le\max_{k\ {\rm active}}p^k.
\]
Hence $p-r_*\le\varepsilon^{1-o(1)}$ and $\kl(p,r_*)=o(\varepsilon/L)$. Write $B=-\log r_*$ and let $t_*$ be the continuous maximizer of the excess in Lemma~\ref{lem:adj}. For sufficiently small $\varepsilon$, it is interior and differs by at most one from any active integer, hence $t_*\sim L/A$ and $(B-A)t_*=o(1)$. Put $x=At_*$ and $z=h e^{Bt_*}$. Since $F(t_*)\ge V$ but $F(t_*)\le\kl(p,r_*)+L_0/t_*$, we have $g(t_*)/\varepsilon\to0$. The identity $p^{t_*}/\varepsilon=(1+o(1))/z$ implies $\log(1+z)/z\to0$ and thus $z\to\infty$. The first-order condition is
\[
 L_0=p^{t_*}\left[(1+x)\log(1+z)-Bt_*\frac{z}{1+z}\right].
\]
Because $x\sim L$, $B/A\to1$ and $z\to\infty$, it gives $z\sim x\log z$. Taking logarithms yields $\log z=\log x+\log\log x+o(1)=\log L+\log\log L+o(1)$ (first $\log x\sim\log z$). But $\log z=-L+At_*+o(1)$. The asserted integer expansion follows.
\end{proof}

For $p=\varepsilon=0.3$, the rational-interval checker brackets a crossing of $F_2,F_3$ at $r\simeq0.26584044372445$, excludes all other sizes and certifies opposite derivatives. By the tangent argument this gives a saddle with $V\simeq0.0932736268422$ and respective cost shares about $0.4020$ and $0.5980$. These decimals describe an interval-certified crossing, not exact expressions for the root or allocation.

\section{Heterogeneous reference panels}\label{sec:hetero}
We now consider $d$ types with independent Bernoulli reference failures of probabilities $p_i\in(0,1)$, populations $n_i$ and additive costs $c_i>0$. This independence is a reference hypothesis only; unsafe dependence remains arbitrary. All subsets are available. For signature $k$ write $|k|=\sum k_i$, $c(k)=\sum c_i k_i$, and
\[
 \mu_k=\bigotimes_i\Bin(k_i,p_i),\qquad
 \nu_k(F)=\varepsilon\delta_k+(1-\varepsilon)
     \int\bigotimes_i\Bin(k_i,\theta_i)\,dF(\theta)
\]
for probability measures $F$ on $[0,1]^d$.

\begin{theorem}[Multitype limit and quantitative convergence]\label{thm:sharpermulti}
Let $N=\min_i n_i$, $c_{\min}=\min_i c_i$, and let $I_{\boldsymbol n}$ be the finite-panel information rate. Under the independent reference, additive costs, unrestricted unsafe dependence and full signature menu above, define
\[
 V_d=\min_F\sup_{k:|k|>0}\D(\mu_k\Vert\nu_k(F))/c(k).
\]
The minimum exists, $I_{\boldsymbol n}\le V_d$, and $I_{\boldsymbol n}\to V_d$ as $N\to\infty$ with fixed parameters. For $1\le K\le N/2$ and
$0<\gamma<1$, put
\[
 A_{N,K,\gamma}=\frac{-\log(1-\gamma)+(K-1)/N}{c_{\min}},\qquad
 B_{K,\gamma}=\frac{-\log(\gamma(1-\varepsilon))}{c_{\min}(K+1)}.
\]
Then the improved finite gap obeys
\[
 0\le V_d-I_{\boldsymbol n}\le \max\{A_{N,K,\gamma}, B_{K,\gamma}-I_{\boldsymbol n}\}.
\]
For any type $i$ and fixed integer $a\ge1$ with $p_i^a<\varepsilon$, define
$b=\kl(p_i^a,\varepsilon)/(ac_i)>0$. If $N\ge a$, $I_{\boldsymbol n}\ge b$.
In particular for $N\ge\max\{2,a\}$ set
\[
 K_N=\max\left\{1,\left\lceil\frac{\log(N/(1-\varepsilon))}{c_{\min} b}\right\rceil\right\}.
\]
Whenever $2K_N\le N$, one has
\[
 0\le V_d-I_{\boldsymbol n}\le \frac{K_N+1}{c_{\min}N}.
\]
For fixed parameters this proves $O(\log N/N)$, without claiming that the
order is sharp or that a limiting optimal design has a bounded support
independent of desired accuracy.
\end{theorem}
\begin{proof}
Weak compactness of probability measures on the cube, continuity of each finite signature kernel, and lower semicontinuity of extended KL give attainment of the limiting minimum. The point mass at the reference parameters is a finite-rate candidate. Each $F$ induces finite unsafe laws by conditionally independent Bernoulli draws; the finite dual and type-count symmetry give $I_{\boldsymbol n}\le V_d$. We now prove the quantitative reverse bound, which also proves convergence.
Let the finite dual minimizing residual be symmetrized within each type. Its
count-vector law induces a mixture of type parameters $\theta_i=S_i/n_i$.
For each signature $k$ of total size at most $K$, multiply
\eqref{eq:multiplicative} over types and take the residual expectation.
The contaminated limiting law is pointwise at least $d_k Q^N_k$, where
$d_k=\prod_i d_{n_i,k_i}\in(0,1]$. Smooth the limiting residual by weight
$\gamma$ at the reference parameters $p_i$. This remains one common admissible
residual mixture for every size, and gives $\widetilde Q_k\ge(1-\gamma)d_k Q^N_k$
as well as $\widetilde Q_k\ge\gamma(1-\varepsilon)\mu_k$. For $|k|\le K$,
\begin{align*}
D(\mu_k\Vert\widetilde Q_k)&\le D(\mu_k\Vert Q^N_k)-\log(1-\gamma)-\log d_k,\\
-\log d_k&\le\sum_i\frac{k_i(k_i-1)}{n_i}\le\frac{|k|(K-1)}{N}.
\end{align*}
Dividing by $c(k)$ bounds the normalized rate by $I_{\boldsymbol n}+A_{N,K,\gamma}$.
For all larger signatures the reference floor instead gives rate at most
$B_{K,\gamma}$, including those not available in the finite panel. The maximum
of the two bounds is a feasible upper bound for the limiting dual; the usual
product-mixture restriction gives the lower inequality.

For the positive floor, query $a$ agents of the chosen type and coarsen the
count to the event of all failures. The reference probability is $p_i^a$ and
under every unsafe law that event has probability at least $\varepsilon$.
Data processing and monotonicity of binary KL in the second parameter above
$p_i^a$ give rate at least $b$. Such an $a$ always exists for $p_i<1$.
Choose $\gamma=1/N$ and $K=K_N$. Now $B_{K,\gamma}\le b\le I_{\boldsymbol n}$,
so the large-signature term contributes no approximation error. Since
$-\log(1-1/N)\le 2/N$, the first bound gives $(K_N+1)/(c_{\min}N)$, and
$K_N=O(\log N)$ eventually satisfies $2K_N\le N$.
\end{proof}

The product domination, logarithmic bound, preservation by finite mixing and
contamination, and both smoothing inequalities are machine-checked in
\texttt{HeterogeneousBound.lean}. The minimax and compactness arguments,
positive information floor and asymptotic choice of parameters are not yet
formalized in Lean. The bound is for fixed $p_i,c_i,\varepsilon$; its constants
may be very large for stringent risks or costly and inaccurate agents.

For signatures of total size at most $K$, the observable laws depend on mixed moments of $F$ up to total degree $K$. There are $\binom{d+K}{K}-1$ nonconstant moments. Carath\'eodory's theorem gives an optimal residual with at most $\binom{d+K}{K}$ atoms. The same moment bound applies at finite $n_i$ using hypergeometric polynomials in the counts.

\begin{proposition}[Dominance of types]
If $p_a\le p_b$ and $c_a\le c_b$, eliminating type $b$ does not lower $V_d$ when there is unlimited supply of type $a$.
\end{proposition}
\begin{proof}
Put $q=(p_b-p_a)/(1-p_a)$. The channel $Y\mapsto Y\lor W$, where $W\sim\operatorname{Bern}(q)$ independently, maps reference $p_a$ to $p_b$ and preserves the all-failure state. Extend any residual measure on the remaining types by setting $\theta_b=\theta_a+(1-\theta_a)q$. For any signature containing type $b$, replace its $b$ queries by additional $a$ queries and garble those outputs independently by the channel. This produces the required laws under both reference and unsafe candidate, with no increase in cost. Data processing bounds the original information rate by the replaced rate. Take the supremum over signatures and infimum over residuals for one inequality; availability of the remaining signatures gives the other.
\end{proof}
This conclusion is not valid without its reference and supply hypotheses.

\begin{proposition}[Product residual obstruction]\label{prop:nonproduct}
For a single fixed signature involving at least two types, no limiting KL-minimizing residual $F$ is concentrated at one parameter vector.
\end{proposition}
\begin{proof}
A boundary parameter of any observed type makes some non-all-ones pattern of positive reference probability impossible, giving infinite KL. A pure optimal residual must thus be interior in the observed coordinates. Define $a_i=(1-p_i)/(1-r_i)$, $d_i=p_i/r_i-a_i$, and
\[
 B_* =\frac{\varepsilon\prod_i(p_i/r_i)^{k_i}}
 {\varepsilon+(1-\varepsilon)\prod_i r_i^{k_i}},\qquad
 \phi(\theta)=\frac{-\prod_i(a_i+d_i\theta_i)^{k_i}
                  +B_*\prod_i\theta_i^{k_i}}{c(k)}.
\]
The function $\phi$ is the KL tangent at the pure residual, as in \eqref{eq:phi}. Necessarily $\theta=r$ minimizes it on the cube. Set $\lambda=B_*\prod_i r_i^{k_i}\in(0,1)$; stationarity requires $d_i=\lambda/r_i$ for each observed type. The Hessian at $r$ on these coordinates is
\[
 \nabla^2\phi(r)=\frac{\lambda(1-\lambda)}{c(k)}
 \left(vv^\top-\operatorname{diag}(k_i/r_i^2)\right),
 \qquad v_i=k_i/r_i.
\]
This follows by differentiating each product twice and using $a_i+d_ir_i=1$. A nonzero vector orthogonal to $v$ exists because at least two types are observed. Its quadratic form is strictly negative. This contradicts the local-minimum condition.
\end{proof}
The homogeneous pure-residual structure therefore does not automatically generalize even to a single mixed signature.

\subsection{Certified advantage of varying composition}

Consider type A with failure probability $1/1000$ and unit cost 3, type B with $3/20$ and unit cost 1, and $\varepsilon=1/200$. Even an arbitrary adaptive policy using only pure-type groups cannot beat the rate of a mixed pair. To see the separation, use the common unsafe product residual with parameters $r_A=44/100000$, $r_B=1496/10000$. Each pure-type group's KL/cost is \eqref{eq:F} divided by the unit cost; for $k>K$, use $F_k\le\kl(p,r)+L_0/(K+1)$. Exact rational logarithm checks for $K_A=2,K_B=6$ yield upper bounds $0.000920775419829$ and $0.000949903807537$, respectively. These bound fixed or adaptive information acquisition by a common null. A mixed pair, whose reference joint failure is $0.00015$, achieves $\kl(0.00015,0.005)/4\simeq0.001083954377059$. The lower bound is by data processing; equality is attainable by assigning mass $\varepsilon$ to pair unanimity, scaling the other outcomes proportionally, and letting all agents of each type share that type's bit. Thus pure groups are not generally sufficient.

More strongly, take 50 agents of each type and allow signatures of total size from one to three. Using \eqref{eq:countnull} and the independently checkable rational bounds from Section~\ref{sec:scale}, we obtain the following inequalities.

\begin{center}
\begin{tabular}{lr}
\toprule Signature $(k_A,k_B)$ & Certified single-signature upper bound\\
\midrule
$(0,1)$ & $0.000000000001$\\
$(0,2)$ & $0.000021067807$\\
$(0,3)$ & $0.000510871058$\\
$(1,0)$ & $0.000799530646$\\
$(1,1)$ & $0.001083954438$\\
$(1,2)$ & $0.000976932280$\\
$(2,0)$ & $0.000833836659$\\
$(2,1)$ & $0.000715832728$\\
$(3,0)$ & $0.000556947294$\\
\bottomrule
\end{tabular}
\end{center}
\noindent
The best certified full-menu interval is $[0.001085334315,0.001085334452]$. Therefore
\begin{equation}\label{eq:strict}
 I_{\rm full}\ge0.001085334315>0.001083954438
 \ge\max_{k} I_{\{k\}}.
\end{equation}
The proposed policy uses signatures $(1,1)$ and $(1,2)$ with frequencies about $97.7931\%$ and $2.2069\%$, with negligible mass on $(0,3)$. This is a strict, though small, advantage of changing composition over any single signature within the menu, not a proof of the precise support of the optimum. The margin is at least about $0.127\%$ relative to the single-signature upper bound. Symmetry gives equality of the compressed and labelled-design values. By Theorem~\ref{thm:cost}, adapting the identities within a single signature cannot exceed its information limit in first-order certification cost. Larger groups outside the menu are not covered by \eqref{eq:strict}.

\subsection{A structural boundary for labelled mixtures}
Complementary model selection is an established topic: FlexRouter
maximizes answer coverage \cite{flexrouter}, while Turkmen et al. optimize
mutual information of predictions with true labels \cite{turkmen}.
Here the objective is log evidence against a composite joint-failure null.
For a nonempty named subset $S$, write $Y_S=\prod_{i\in S}X_i$,
$p_S=\Pp(Y_S=1)$ under the reference law and $c_S>0$ for its cost.
The following separates simple risk-coverage selection from the
joint-pattern evidence designs of this manuscript.
\begin{proposition}[No mixing gain with monotone all-failure-only scores]
Let each nonempty named $S$ return only $Y_S$, with positive
scores $e_S(0)\ge e_S(1)$ and positive costs $c_S$.
Under unrestricted unsafe latent laws with $r\ge\varepsilon$,
the maximal log growth per cost over any randomized mixture of
these monotone scores is
\[
 \max_S \frac{\kl(p_S,\varepsilon)\,\ind\{p_S<\varepsilon\}}{c_S}.
\]
\end{proposition}
\begin{proof}
All monotone action factors attain their maximal state expectations
simultaneously at the all-success state. The null worst expectation
is therefore exactly $\sum_S\pi_S z_S$, where
$z_S=(1-\varepsilon)e_S(0)+\varepsilon e_S(1)>0$.
This upper bound is attained by putting mass $\varepsilon$ on
the all-failure state and the rest on all-success.
If $\sum\pi_S z_S\le1$, then $\sum\pi_S\log z_S\le0$
by $\log z\le z-1$. Normalize each score by $z_S$.
The normalized binary score has expectation one at
$\varepsilon$. If $p_S<\varepsilon$, its greatest log growth
is $\kl(p_S,\varepsilon)$ by Gibbs' inequality, attained by
the binary likelihood ratio (or approached with positive scores
at $p_S=0$). If $p_S\ge\varepsilon$,
monotonicity gives expectation at most one under $p_S$ and
hence log growth at most zero. Thus mixed log growth is at most
$\sum\pi_S c_S$ times the maximum fixed-subset rate, and the
best fixed subset attains the supremum.
\end{proof}
The mixture-normalization and weighted-rate steps are machine-checked.
Full labelled outcome vectors, nonmonotone scores or adaptation
can escape the restrictions of this proposition; it does not assert
that arbitrary mixtures are useless. In particular full-pattern
scores can exploit joint patterns beyond a single all-failure bit.
Choosing by conditional joint failure (coverage complementarity)
is possible for each observed task stratum $g$. If that stratum is
observed before auditing, certify $r_g\le\varepsilon_g$ with its own
error allocation. When all such bounds hold and known population
weights are $w_g$, the pooled risk is at most
$\sum_g w_g\varepsilon_g$; unknown or changing weights require separate
bounds or a worst-stratum guarantee. Selecting a subset retrospectively
on the same evaluation cases is not covered.

\section{Numerical certificates and scalability}\label{sec:experiments}
The accompanying standard-library checker verifies rational candidates and outward-rounded KL interval bounds. The logarithm evaluation uses
\[
 \log x=2\sum_{j=0}^{m-1}\frac{u^{2j+1}}{2j+1}+R_m,
 \qquad u=(x-1)/(x+1),
\]
with $0\le R_m\le 2u^{2m+1}/((2m+1)(1-u^2))$ for $1\le x\le2$, scaling positive arguments by powers of two. Candidate feasibility is checked by exact finite sums. The code checks the certificate, not the general handwritten analytic proof.

Table~\ref{tab:scale} shows synthetic count designs with group sizes $1,\ldots,K$ and cost $k$. The four-agent reference is independent Bernoulli$(1/2)$ and $\varepsilon=0.2$; the reference for 32, 100, and 500 agents has exactly $n/2$ failures each case, and the 1000-agent reference has counts 200 or 500 with probabilities $4/5,1/5$. For these last four cases $\varepsilon=0.05$. Reference dependence is unrestricted in the general formulation.
\begin{table}[htbp]
\centering
\caption{Synthetic oracle-profile information bounds. Runtimes are descriptive single-run measurements of the candidate search, excluding external review. Relative interval widths are below $0.002\%$.}
\label{tab:scale}
\begin{tabular}{rrrlr}
\toprule
$n$ & $K$ & States & Certified interval & Seconds\\
\midrule
4 &3&5&$[0.006553394798,0.006553395098]$&0.10\\
32&6&33&$[0.005667193811,0.005667261061]$&0.22\\
100&6&101&$[0.004938078432,0.004938078471]$&0.27\\
500&6&501&$[0.004692767030,0.004692767049]$&0.28\\
1000&8&1001&$[0.007101711273,0.007101832730]$&1.95\\
\bottomrule
\end{tabular}
\end{table}

The saved 1000-agent candidate chooses five agents nearly every round; the interval does not establish exact uniqueness of size five or optimality among larger query sizes. These are scalable structured examples, not a general benchmark for heterogeneous labelled ensembles.

For the four-agent pair example in Section~\ref{sec:model}, a separate exact rational score has factors
\[
 e=\left(\frac{2423967}{2458888},\frac{649533}{614722},
           \frac{1125033}{1229444}\right).
\]
The checker evaluates the five unsafe simplex vertices and bounds the oracle expected number of agent calls at $\alpha=0.01$ strictly below 5241 (two calls per pair). This bound pertains only to that particular fixed-pair policy and iid fair-bit reference; it is not the general optimum for the menu in Table~\ref{tab:scale}.

\section{Exploratory analysis of recorded AI judges}\label{sec:emp}

\subsection{Data and endpoint}
We use existing JudgeBench outcomes \cite{judgebench}, not newly solicited model responses. The pinned source revision is
\href{https://github.com/ScalerLab/JudgeBench/tree/e2c52c284e735e139b3daa61c206ee208f36c461}{JudgeBench repository, revision \texttt{e2c52c2}} (full hash in the supplementary extract).
The extract contains 16 recorded Arena-Hard judge outcome files: 11 judges on 350 GPT-4o-generated response pairs, and five of those judges on 270 Claude-3.5-Sonnet-generated pairs. There are $11\cdot350+5\cdot270=5200$ two-order protocols (10,400 recorded order-specific decisions). Under the repository's positive-counter success criterion, judge outcomes from both presentation orders are given signed correct/wrong scores of $+1,-1$ and ties or nulls zero. A judge fails if its summed score is not positive. Thus the failure event includes abstention and tie outcomes; it is not equivalent to a wrong acceptance. As a secondary endpoint, we report strictly wrong net preference. All costs in this exploratory analysis are one unit per judge protocol (two order-specific calls), regardless of model, price, latency or tokens.

On the complete 350-pair, eleven-judge panel, simultaneous failure occurred on $8/350=2.2857\%$ of pairs, compared with $0.0169456\%$ obtained by multiplying the eleven empirical marginal failure proportions, a factor about 135. The mean pairwise phi coefficient is 0.2702. Strictly wrong net preference by all eleven occurred on $1/350$ pairs. These are descriptive estimates on curated benchmark data, not a general population risk estimate or an estimate of all-model wrong-answer probability.

\subsection{Oracle identification of empirical profiles}

After joining on IDs and checking reference labels, a grouped, source-stratified split produces 216 training and 134 test pairs for the eleven-judge panel; source/question identifiers plus normalized question hashes prevent detected question overlap. For uniform groups of size $k$, compute the exact empirical test count profile $p_j$ using \eqref{eq:hyper} and the observed full counts. The LP in Proposition~\ref{prop:identify} reduces to
\[
 \max q_n,\quad q_s\ge0,\quad \sum_s H_k(j\mid s)q_s=p_j\quad\forall j.
\]
Normalization follows by summing the equations. The dual witness satisfies $\sum_j y_jH_k(j\mid s)\ge\ind_{\{s=n\}}$ and has equal rational objective. Table~\ref{tab:id} gives the sharp empirical bounds, not population-level confidence intervals.
\begin{table}[htbp]
\centering
\caption{Largest risk compatible with the exact held-out empirical uniform-subset count profile ($n=11$, 134 pairs). The observed full-panel failure rate is $2/134=1.4925\%$.}
\label{tab:id}
\small\setlength{\tabcolsep}{3.9pt}
\begin{tabular}{rrrrrrrrrrrr}
\toprule
$k$&1&2&3&4&5&6&7&8&9&10&11\\
\midrule
Risk (\%)&49.05&23.85&13.15&8.42&5.62&3.62&2.96&1.79&1.62&1.52&1.49\\
\bottomrule
\end{tabular}
\end{table}

In particular the target $5\%$ cannot be identified using uniform groups of up to five, even with exact population profiles equal to these empirical ones; smaller uniform count laws are obtained by thinning the size-five count law. At size six the sharp bound is $17/469<0.05$, so this target becomes identifiable. This is a statement about one exact empirical profile and a specified menu, not a universal bound on labelled experiment designs.

\subsection{Holdout replay}
Score factors and action policies are fitted on training cases, retaining complete failure counts for uniform experiments. We compare fixed uniform group size, optimized uniform group sizes 1--5, majority-coarsened uniform groups, full-panel unanimity, a training-selected fixed labelled group (size 1--5, one Bernoulli outcome for unanimity), and a screened labelled pattern design. The latter uses a screened set of at most six models, retains three groups per size when available, and fits a piecewise-linear approximation to \eqref{eq:persp}. A training-only fallback to the best fixed labelled score is used if the candidate is worse. The null for the screened panel is a conservative null for the original full panel, because all-panel failure implies screened-panel failure. All saved score-policy factors are rationally normalized and checked, including the labelled ones.

The holdout estimates each score's expected log growth per unit cost on the recorded joint vectors. In addition, we independently replay 10,000 trajectories per method and threshold, each drawing cases with replacement from the held-out empirical law, with fresh randomized actions and a maximum budget of 600 protocols. These are simulations on a finite empirical distribution, not fresh model outcomes or 10,000 independent validation cases. The benchmark comparisons are exploratory, including choices made after initial inspection, with no preregistered external test. Table~\ref{tab:replay} uses $\varepsilon=0.2$, $\alpha=0.05$ as illustrative thresholds.
\begin{table}[htbp]
\centering
\caption{Holdout replay on the 134 GPT-generated response pairs. Conditional costs are not uncensored expectations.}
\label{tab:replay}
\begin{tabular}{lrrr}
\toprule
Method & Log rate & Certified (\%) & Conditional cost\\
\midrule
Optimized uniform sizes &0.0105105&91.13&241.10\\
Best fixed uniform size &0.0105105&91.13&241.10\\
Majority-coarsened &0.0001285&0&--\\
Full-panel unanimity &0.0147147&99.58&209.09\\
Best fixed labelled group &0.0175111&97.93&166.79\\
Optimized labelled patterns &0.0182943&97.85&156.44\\
\bottomrule
\end{tabular}
\end{table}

The labelled mixture has an estimated $4.47\%$ higher log rate than the fixed labelled group, but a paired source-stratified bootstrap (10,000 draws over 134 cases) gives a descriptive 95\% percentile interval $[-0.0017145,0.0030347]$ for the log-rate difference, which includes zero. Its conditional cost is lower at similar certification proportions; full-panel testing certifies more often within the cap. Optimized uniform groups chose the same fixed size in this comparison. At $\varepsilon=0.10$ full-panel testing outperformed the partial designs on finite-budget certification proportion; at $\varepsilon=0.05$ none of the methods certified within 600 protocols in 10,000 replays. The mathematical identification threshold alone does not ensure finite-budget power.

For an exploratory shift challenge, use the five shared judges, train on the complete GPT panel, and test on 179 Claude-pair cases after removing 91 overlapping questions by the identifier/hash rule. Training joint failure was $46/350=13.14\%$, and test joint failure was $34/179=18.99\%$. At the post hoc target $\varepsilon=0.15$ the test empirical distribution is unsafe; no method certified in 10,000 replays within the cap. At $\varepsilon=0.20$ the test distribution is nominally safe but the full-count and pattern methods have low certificate proportions (about 3.4--4.22\%); performance need not transfer across populations. These observations are consistent with the validity theorem, not an experimental proof of its universal guarantee.

The exact checker verifies 36 saved score feasibility certificates and 16 primal/dual empirical identification witnesses. This validates algebraic feasibility of the specified saved objects, not actual deployment performance, the gold labels, or the absence of all possible leakage or selection biases.

\section{Larger recorded-score validation on RewardBench}
\label{sec:rewardbench}
\subsection{Data and evaluation design}
RewardBench \cite{rewardbench} provides recorded preferences for real reward and judge model protocols. We define failure as not selecting the benchmark-preferred response; this need not be equivalent to producing a factually incorrect answer. The pinned public score release and filtered dataset are documented in the supplementary reproducibility note. Of 167 inspected score files, 139 have complete binary outcomes for all 2,985 cases and matching subset sequences. These represent 106 distinct model identifiers, since different scoring variants of a single model are separate protocols. No fresh model calls were made.

The most directly verified panel comprises 58 files with exact case ID and subset matches on all 2,985 cases. For the other 81 files, which lack case identifiers, we require that the normalized reference prompt occur in the recorded formatted prompt and that the subset agree for every retained row. The wider panel contains all 139 protocols on 2,594 unique normalized prompts, yielding 360,566 aligned outcome bits. A stricter sensitivity panel of 2,169 rows additionally requires both reference answer texts to occur in each of the 81 files after whitespace normalization. These overlapping panels are not independent replications. Mean pairwise phi correlations are respectively 0.2343, 0.1887 and 0.2083. No simultaneous full-panel failure was observed; the population risk is not necessarily zero.

A deterministic grouped split by shared prompt hash or ID is used to separate training and holdout cases. The three panels have respectively 1,187, 1,017 and 868 holdout cases. Candidate designs are fitted on training only. We retain uniform count groups of sizes 1--12, a fixed labelled baseline selected by a width-32 beam search up to size eight, and a screened labelled pattern mixture. This fixed baseline is not claimed to be globally optimal over all subsets. The mixture uses a training-only fallback to the corresponding fixed baseline if its training rate is lower. The risk thresholds are 1\%, 2\%, 5\% and 10\%; the false-certification level is $\alpha=0.05$. Each selected protocol costs one unit regardless of model size or latency. We compute held-out empirical log-growth rates and 3,000 iid replay trajectories per method and threshold, with caps of 600 and 2,000 calls. Replay resamples recorded joint outcomes, not fresh population cases; restricted mean cost assigns the cap to trajectories not certified.

\subsection{Identification and comparative performance}
For the wide panel the sharp compatible risk bounds computed from the exact empirical uniform count laws at group sizes one through five are 31.1121\%, 7.5227\%, 3.5532\%, 1.3182\% and 0.7925\%. The 5\% target is not identifiable from uniform groups of one or two but becomes identifiable at size three; 1\% requires size five. The same size implications hold for the two other panels. These are exact bounds for the empirical profiles, not population confidence intervals. Rational primal and dual witnesses verify all 36 identification bounds across panels and sizes, and the independent arithmetic checker validates 72 saved score-policy factors.

\begin{table}[htbp]
\centering
\caption{RewardBench wide panel: held-out log rate per protocol, replay certification proportion and restricted mean calls at the 2,000-call cap ($\varepsilon=\alpha=0.05$). No crossing by the full-panel comparator is possible at this particular cap.}
\label{tab:rewardbench}
\begin{tabular}{lrrr}
\toprule
Method & Log rate & Certified (\%) & Mean calls\\
\midrule
Optimized uniform sizes &0.0036611&95.23&805.0\\
Best fixed uniform size &0.0036722&95.63&805.3\\
Majority-coarsened &0.0000174&0&2000.0\\
Full-panel unanimity &0.0003667&0&2000.0\\
Best beam-selected labelled &0.0101344&99.87&299.4\\
Optimized labelled patterns &0.0118631&99.93&256.5\\
\bottomrule
\end{tabular}
\end{table}

At the illustrative 5\% threshold, the screened labelled policy improves held-out empirical log rate by 17.06\% and restricted mean calls by 14.33\% relative to the strong fixed labelled baseline (Table~\ref{tab:rewardbench}). A paired grouped bootstrap gives a descriptive 95\% interval $[0.000378,0.002903]$ for the log-rate difference. On the strict pair-text sensitivity panel the corresponding gains are 12.95\% and 9.81\%, with interval $[0.000151,0.002047]$; on the direct-ID panel they are 6.96\% and 7.88\%, with interval $[0.000179,0.000943]$. These comparisons are exploratory, not preregistered or adjusted for multiple comparisons, and concern overlapping panels. The wide-panel policy mixes three nested labelled subsets of sizes one, two and three.

Performance is not uniformly improved: at 1\% the labelled policies have negative holdout log-growth rates in some settings; at 2\% the strict-panel mixture underperforms the fixed labelled comparator. At 10\% the gains are smaller and the wide and strict-panel log-rate difference intervals include zero. In simulated unsafe stress scenarios, a common all-failure atom is injected at the target threshold or twice that threshold. Among 72 scenarios (3,000 trajectories each), the highest observed false-certification fraction is 3.5\%. This simulation is a limited check, not a proof of validity, which depends on the specified null and score inequalities.

\subsection{Research software and independent certificate arithmetic}
The supplement contains \texttt{corverify}~0.7.0, a Python source package for
count-signature and small labelled-subset models. Its API produces numerical
candidate designs, exact rational score validity checks over every latent
state, rigorous log-rate intervals, and a repaired rational upper LP witness
for the sharp compatible risk. It provides fixed-policy sequential monitoring
with exact rational wealth and action randomization. The solver is not
trusted for validity; the computed gap is the reported guarantee and the
software itself has not been formally verified. The current package passes 56 automated tests,
including corrupted certificates, exact hypergeometric identities, a
heterogeneous panel, stored-design round trip, robust scenario certificates, and historical-risk monitoring.

For an illustrative real-data integration test we reused the existing
11-protocol JudgeBench split (216 training, 134 held-out cases; failure defined
by two-order score $\le0$). With a threshold $\varepsilon=0.05$ and costs per
protocol equal, the count-menu design proposed sizes 10 and 11 with action
probabilities approximately $0.724$ and $0.276$. Its outward-rounded, rationally checked training-rate
interval was $[0.0004822616,0.0004822746]$, compared with
$[0.0004796787,0.0004796790]$ for the training-selected fixed full panel.
The held-out log rates were $0.00117682$ and $0.00120614$, respectively, a
roughly 2.4\% disadvantage for the mixture. The empirical holdout all-fail
rate was $2/134$. These are descriptive recorded-score estimates, not an
independent prospective trial or confidence statement. No new model calls
were made. More flexible design can improve the oracle objective without
improving held-out performance; this negative result is retained. The library
has not been publicly released and assumes the specified fresh truth-labelled
case and randomized observation protocol at deployment.

\section{External benchmark replication and held-out comparisons}
\label{sec:external}
We use a frozen retrospective protocol on two different public
benchmarks: MMLU-ProX recorded exact-match outcomes \cite{mmluproxdata}
and SWE-bench Verified submitted resolution maps \cite{swebenchdata}.
These test the all-failure endpoint for redundant solvers rather than
judges. A successful answer or patch is determined by the benchmark
reference or test oracle; no new model evaluations or patch executions
were performed. The results are conditional on these datasets and
protocols, not an evaluation of unseen live deployment. The same archived holdouts have been reused in exploratory analyses within this project; they are not untouched project-wide holdouts.

The MMLU-ProX panel comprises six model families and 2,829 base questions
in health, computer science, history and mathematics, with English and
French evaluations (5,658 aligned question-language cases). The public
source is pinned (full hash in supplement) to commit
\texttt{7ed529332cc7}.
Question IDs, document and target hashes, and source IDs agree within each
aligned panel; translations are matched by the common source IDs. The SWE
panel comprises eight complete 500-task submission maps from the same
mini-SWE-agent v1.0.0 cohort, with a sensitivity analysis on the 406
complete cases across ten configurations (two incomplete maps). Missing
outcomes are not assigned failures. The source experiments repository is
pinned (full hash in supplement) to commit \texttt{958de2dd2178};
seven submission repositories also provide matched complete per-task
cost maps at independently saved revisions. All files and alignment
checks are documented in the supplement.

\begin{table}[htbp]
\centering
\caption{Observed all-failure probabilities and marginal-product counterfactuals.
These ratios describe the recorded populations, not model-independent estimates.}
\begin{tabular}{lrrrr}
\toprule
Panel & Cases & Observed & Product & Ratio\\
\midrule
MMLU-ProX & 5658 & 13.82\% & 0.692\% & 20.0\\
SWE, complete maps & 500 & 21.60\% & 0.303\% & 71.4\\
SWE, complete-case sensitivity & 406 & 20.94\% & 0.169\% & 124.1\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Evaluation protocol.}
A deterministic SHA-256 split assigns three of five folds to training.
Translations of the same question are kept together. The main MMLU
training and holdout counts are 3,432 and 2,226 question-language rows;
SWE has 306 and 194 tasks. All candidate decisions use training only.
We fit smoothed count laws and compare nominal and scenario-robust
size mixtures, a training-best fixed random size, the full panel, and
a stronger fixed labelled subset selected by enumeration of all
nonempty subsets, scoring its binary all-failure event. A labelled
subset's all-failure risk is at least the full-panel risk, giving a
valid conservative score. Robust scenarios are training
language/subject groups or repository groups. These groups are not a
confidence set for the future law. Candidate null constraints are
checked over all latent counts in rational arithmetic; observed log
rates are estimated from held-out empirical profiles.

\begin{table}[htbp]
\centering
\caption{Holdout expected log evidence per agent call, multiplied by $10^3$.
Rows with strictly positive nominal evidence shown; all training-selected
scores yield zero at the 5\% and 10\% thresholds on these panels.}
\small
\begin{tabular}{lrrrrrr}
\toprule
Panel & $\varepsilon$ & Nominal & Robust & Fixed size & Full & Fixed label\\
\midrule
MMLU & .20 & 2.044 & 1.503 & 1.953 & 1.953 & 1.954\\
MMLU & .30 & 13.172 & 12.420 & 11.736 & 11.536 & 10.728\\
MMLU & .40 & 33.896 & 32.525 & 28.825 & 26.841 & 29.031\\
SWE 8 & .30 & 4.770 & 0 & 3.870 & 3.593 & 4.376\\
SWE 8 & .40 & 19.809 & 12.744 & 16.099 & 13.182 & 26.303\\
SWE 10 & .30 & 4.156 & 1.267 & 3.517 & 3.149 & 5.417\\
SWE 10 & .40 & 15.960 & 12.336 & 13.427 & 10.605 & 26.021\\
\bottomrule
\end{tabular}
\end{table}

The nominal mixture improves over the fixed random size by 4.7--17.6\%
on MMLU and 23.0--23.3\% on the eight-configuration SWE panel at the
positive-evidence thresholds. It does not uniformly beat the stronger
labelled baseline; in particular this baseline is better on SWE at
40\%, and in both positive rows of the ten-configuration sensitivity
analysis. At 30\%, 1,500 IID resampling replays from the eight-panel
holdout, each with a 1,000 agent-call budget and a 5\% false-certification
target, give crossing frequencies 89.7\% (nominal), 78.5\% (fixed size),
72.0\% (full) and 86.7\% (fixed label). The paired stratified cluster
bootstrap (1,200 replications) gives a descriptive 95\% interval
$[0.000346,0.001373]$ for the SWE 30\% nominal-minus-fixed-size rate
difference; for MMLU at 30\% it gives $[0.001010,0.001868]$. The
intervals are not adjusted for multiple comparisons, and the replay
frequencies are simulated, not prospective coverage or power measurements.

At MMLU's 40\% threshold the robust mixture improves the worst held-out
group rate from 0.004306 to 0.010252, but loses pooled information.
At SWE's 30\% threshold the training other-repositories group has
all-fail risk above the threshold, so the robust fit produces zero
evidence. At SWE's 40\% threshold the robust fit actually has a lower
worst held-out group rate than nominal: 0.007415 versus 0.008226.
An English-training/French-holdout transfer using disjoint base questions
gives nominal and robust rates 0.008671 and 0.009518 at 30\%, while the
fixed labelled score yields $-0.007597$. At 40\%, those rates are 0.025404,
0.026543 and $-0.010318$. The fixed full panel achieves 0.023280 in the
last comparison with a better worst-group rate than the robust fit.
Transfer thus motivates robustification but does not establish uniform
dominance.

\paragraph{Recorded costs.}
On seven complete SWE cost maps we compare fixed named subsets optimized
using training mean recorded charges versus unit-cost optimization.
At the 40\% threshold, the held-out log evidence per recorded cost unit
is 0.054845 versus 0.034222 (full panel 0.036522); mean held-out charges
per case are 0.9484 versus 1.5372 (full panel 2.7571). At 30\% the two
subset choices coincide, yielding 0.009862 versus 0.009523 for the full
panel. At 5\%, 10\%, and 20\% the fitted fixed-subset scores are trivial.
An additional two-type mixed design uses training mean costs to define
cheap and expensive groups and the empirical held-out mean charge to
evaluate rates. Its 10\% and 20\% comparisons are complete and yield
zero evidence. Its 30\% and 40\% optimization was not completed; no
relative mixed-policy advantage under real recorded costs is claimed.
The charges are historical reported costs, not fixed known future prices;
a random cost budget requires a separate stopping analysis.

\subsection{Held-out Spanish evaluations and task-conditioned selection}\label{sec:spanish}
We locked a local evaluation protocol before retrieving 30 new
MMLU-ProX outcome files from the same pinned revision, for six models
and Spanish biology, chemistry, economics, physics and psychology.
All fitting used only the old English/French four-subject pool.
The 4,790 aligned new rows (28,740 outcomes) had neither duplicate
source IDs nor overlap with fitting source IDs. Observed full-failure
risk was 15.24\%, versus the 1.48\% product of marginals.
The data were recorded before this study, so this is a locked
retrospective holdout, not prospective LLM inference or a public
third-party preregistration. The protocol and design hashes are
provided locally.

\begin{table}[htbp]
\centering
\caption{Spanish holdout log evidence per query ($10^3$ units). All
policy decisions were fitted on prior data; no holdout tuning.}
\small
\begin{tabular}{lrrr}
\toprule
Method & $\varepsilon=.20$ & $.30$ & $.40$\\
\midrule
Fixed named binary & 1.125 & 9.690 & 21.014\\
Full binary & 1.125 & 9.690 & 24.159\\
Fixed random size & 1.124 & 9.332 & 22.993\\
Count mixture & 1.052 & 9.861 & 26.385\\
Labelled pattern mixture (initial) & 1.050 & 10.461 & $-14.269$\\
Labelled pattern (training-only retry) & -- & -- & 29.684\\
\bottomrule
\end{tabular}
\end{table}
At $.30$ the full-pattern mixture improves on the fixed named binary
score by 7.96\%; the exploratory paired cluster bootstrap interval
for the difference is $[0.000148,0.001425]$ (1,200 resamples;
no multiplicity adjustment). At $.40$ the initial numerical
optimization failed to close its training gap and had negative
holdout growth. A warm-started retry using only the old training
data, locked before holdout analysis, gave a training rate bracket
$[0.04063120,0.04063592]$ and holdout rate 0.029684, compared with
0.021014 for the fixed named score. Both attempts are retained.
At $.20$ the fixed named score is better than the mixtures.
Full-pattern and count reference smoothing differ; interval
certificates bound the stated training problems, not generalization.
No uniform superiority is claimed.

At the same four-query budget, task-conditioned selection (trained
separately by language/subject or repository family) reduced held-out
joint-failure risk on the earlier MMLU split from 18.19\% for the
pooled named group to 16.85\%. On the earlier SWE split it gave
19.07\% versus 20.62\% pooled, but the simpler top-marginal rule
achieved 18.04\%. The new Spanish fixed four-name group yielded
19.12\% versus 19.67\% for top marginals; at five queries the
top-marginal group was better (16.89\% versus 17.39\%).
These are descriptive coverage comparisons, not evidence that correct
answers are selected without the oracle.

\clearpage
\part{Changing risk, surveillance and maintenance of certification}\label{part:dynamic}

\section{Uncertain and changing verifier profiles}\label{sec:drift}

The baseline unsafe test addresses the hypothesis that every conditional risk is at least $\varepsilon$. We now distinguish robust evidence growth, historical risk under arbitrary change, and tracking a changing oracle. None requires statistical independence between verifiers.

\subsection{Robust growth over alternative scenarios}
Let $C$ be the convex hull of finitely many candidate attainable profiles $P^{(s)}$ (not necessarily a statistically calibrated confidence set).
For a valid design $d=(\pi,e)$ define $G(P,d)=\sum_{a,y}\pi_aP_a(y)\log e_a(y)/c(\pi)$.
We take the supremum over strictly positive factors, allowing a limit at zero.
\begin{theorem}[Scenario minimax and robust identification]\label{thm:robust}
The best worst-scenario log-growth rate is
\[
 I_{\rm rob}=\sup_d\min_s G(P^{(s)},d)
 =\min_{P\in C} I(P,\varepsilon)
 =\min_{P\in C,Q\in\U}\max_a\frac{\D(P_a\Vert Q_a)}{c_a}.
\]
In particular $I_{\rm rob}=0$ if and only if $C$ intersects the set of attainable unsafe profiles.
\end{theorem}
\begin{proof}
For $B>0$ restrict scores to $[e^{-B},e^B]$ and write $w_a=\pi_a/c(\pi)$, $z_{ay}=w_ae_a(y)$. The constraints $\sum_a c_aw_a=1$, $e^{-B}w_a\le z_{ay}\le e^Bw_a$, and $\sup_{Q\in\U}\sum_{ay}Q_a(y)z_{ay}\le\sum_aw_a$ define a compact convex set. The objective $\sum_{ay}P_a(y)w_a\log(z_{ay}/w_a)$ is concave in the design, linear in $P$, and continuous including $w_a=0$, since the log ratio is bounded. The convex minimax theorem exchanges max and min. The clipped oracle value $I_B(P)$ is continuous in $P$ and increases to $I(P,\varepsilon)$ by Proposition~\ref{prop:log}: strictly positive factors approximate the optimal factors by mixing with the unit score, then fit within sufficiently wide clipping bounds. For any increasing sequence $B_j\to\infty$, the minima over compact $C$ increase to the minimum of the limit: for any level below the latter, the nested closed sublevel sets cannot all be nonempty. The minimum over scenarios equals the minimum over their convex hull by linearity. Now apply Theorem~\ref{thm:minimax}. Compactness and lower semicontinuity of extended KL give attainment of the final minimum; nonnegativity and the equality condition for KL give the criterion.
\end{proof}
\begin{example}
With two agents, singleton observations only and unit costs, take independent reference scenarios with failure probabilities $(0.05,0.8)$ and $(0.8,0.05)$, and $\varepsilon=0.2$. Both individually have all-fail risk $0.04$ and a positive information rate from the reliable agent. Yet the midpoint profile has both marginal risks $0.425$, attainable by a law placing mass $0.425$ on simultaneous failure and the rest on simultaneous success. Thus robust growth is exactly zero. Even perfect estimation of the two scenario profiles does not resolve the obstruction for this common design.
\end{example}

\subsection{Anytime confidence for weighted historical risk}
At each round let $Q_t$ be the actual conditional latent law, potentially dependent on the entire history but not on the randomized current action given that history. Write $r_t=Q_t(\one)$ and choose a strictly positive score predictably. With $f_t(x)=\sum_{ay}\pi_{t,a}K_a(y\mid x)e_{t,a}(y)$ put
\[
 A_t=\max_x f_t(x),\quad L_t=A_t-f_t(\one),\quad
 \Lambda_t=\sum_{s\le t}L_s,\quad
 \bar r_t=\frac{\sum_{s\le t}L_sr_s}{\Lambda_t}.
\]
The average is defined when $\Lambda_t>0$; all these weights are predictable.

\begin{theorem}[Historical risk confidence sequence]\label{thm:historical}
For $0<\alpha<1$, with probability at least $1-\alpha$, simultaneously at every $t$ with $\Lambda_t>0$,
\[
 \bar r_t < \frac{\sum_{s\le t}A_s-t(\alpha M_t)^{1/t}}{\Lambda_t}.
\]
Consequently clipping the right side to $[0,1]$ yields a (weak) upper confidence bound, taking one when $\Lambda_t=0$. One may test a candidate threshold $u$ by exact arithmetic: certify $\bar r_t<u$ if $\alpha M_t\ge[(\sum_{s\le t}A_s-u\Lambda_t)/t]^t$ when the bracket is positive, or if the bracket is nonpositive.
\end{theorem}
\begin{proof}
The conditional expected factor is at most $Z_t=A_t-L_t r_t>0$, by isolating the mass on $\one$. Thus $W_t=M_t/\prod_{s\le t}Z_s$ is a nonnegative supermartingale starting at one, even if $Q_t$ changes adaptively. Ville's bound gives $W_t<1/\alpha$ simultaneously except on an event of probability at most $\alpha$. Arithmetic--geometric mean bounds $\prod Z_s\le[(\sum A_s-\Lambda_t\bar r_t)/t]^t$. Rearrangement gives the claim, uniformly even for data-dependent threshold selection. A nonpositive bracket implies incompatibility with $\bar r_t\ge u$ and positivity of all $Z_s$.
\end{proof}
If all informative rounds have sensitivity at least a specified $L_*>0$, replacing a score by $1+(L_*/L_t)(e_t-1)$ makes its new sensitivity exactly $L_*$ while preserving validity. This yields equal weights on those rounds. Unit-score pilot rounds have zero sensitivity, so their risks do not contribute to the weighted estimand. Without an assumption relating their risks to observed rounds one cannot include them in an ordinary average.

\begin{corollary}[Current-risk bound under limited drift]
If $|r_{s+1}-r_s|\le d_0$ pathwise for all consecutive rounds, the same event gives
\[
 r_t\le\min\left(1,U_t+d_0\frac{\sum_{s\le t}L_s(t-s)}{\Lambda_t}\right)
\]
for $\Lambda_t>0$, where $U_t$ is the clipped historical bound.
\end{corollary}
\begin{proof}
For every $s\le t$, telescoping gives $r_t\le r_s+d_0(t-s)$; multiply by $L_s$ and sum.
\end{proof}
The drift bound is an externally justified assumption, not estimated by the method. Without a linking assumption any past history can precede an arbitrary next-round risk. In particular historical evidence does not confer prospective safety after a model update. The result is a specialization of nonnegative-supermartingale inference on changing conditional means, not a claim that anytime inference is new.

\subsection{Learning a changing oracle}
Restrict scores to $[e^{-B},e^B]$ as in the robust proof. Let $\eta(P,R)=\max_a\|P_a-R_a\|_1$.
\begin{proposition}[Forecast error and tracking]\label{prop:track}
If $d_R$ is within $\delta$ of the clipped oracle rate $I_B(R)$, then
\[
 I_B(P)-G(P,d_R)\le 2B\eta(P,R)/c_{\min}+\delta.
\]
Partition a horizon $T$ into $J=\lceil T/H\rceil$ blocks of length at most $H$. In each block use $m$ pilot observations per action, with unit scores, then compute a design from the pilot empirical profiles and exploit within the block. Assume $m|\A|\le H$; a short final block may terminate in the pilot. With pseudo-count $\kappa\ge0$, let $d_{\max}=\max_a|\mathcal Y_a|$, $D_*=\sum_a|\mathcal Y_a|$, and
\[
 \beta=d_{\max}\sqrt{\frac{\log(2JD_*/\xi)}{2m}}+
 \max_a\frac{2|\mathcal Y_a|\kappa}{m+|\mathcal Y_a|\kappa}.
\]
Let $V_T=\sum_{t<T}\eta(P_{t+1},P_t)$ be the realized conditional-profile variation. Then with probability at least $1-\xi$ the conditional pseudo-regret satisfies
\[
 \begin{split}
 R_T&:=\sum_{t\le T}\big[c(\pi_t)I_B(P_t)-\E[\log e_{t,a_t}(Y_t)\mid\mathcal F_{t-1}]\big]\\
 &\le\frac{Bc_{\max}}{c_{\min}}\left(J|\A|m+2T\beta+2HV_T\right)
       +c_{\max}\sum_{t\text{ exploit}}\delta_t .
 \end{split}
\]
Here $\delta_t$ denotes the additive oracle-rate gap of the actual computed design relative to its forecast. The comparator uses the algorithm's predictable conditional expected cost $c(\pi_t)$, not the oracle's own cost or the realized random action cost $c_{a_t}$. The finite bound holds for the stated fixed $H,m$; tuning these parameters for the subsequent variation-dependent rate requires a known deterministic upper bound on $V_T$.
\end{proposition}
\begin{proof}
For any clipped design the difference between its two rates is at most $B\eta(P,R)/c_{\min}$; taking suprema gives the same Lipschitz bound for $I_B$. Apply both inequalities and the forecast gap. During the pilot, bounded indicator martingale differences and Hoeffding's inequality give simultaneous coordinate errors relative to the average of the conditional profiles at pilot times; a union bound over $JD_*$ coordinates and smoothing give the stated $\beta$. Every such average differs from any current profile within its block by at most that block's total variation. Hence each exploit round pays at most $c_{\max}[2B(\beta+V_{\rm block})/c_{\min}+\delta_t]$. Pilot regret per round is at most $Bc_{\max}/c_{\min}$ since $I_B\le B/c_{\min}$. Sum and use $\sum V_{\rm block}\le V_T$. The bound compares conditional expected log growth, not realized growth or stopping cost.
\end{proof}
For fixed finite menu, bounded $B$, and a deterministic known upper bound on variation, choosing $m$ of order $H^{2/3}$ and balancing $T H^{-1/3}$ against $HV_T$ yields an illustrative bound of order $\widetilde O(T^{2/3}+T^{3/4}V_T^{1/4})$ with exact optimization (or sufficiently small cumulative gaps). This is not a minimax lower bound or a claim of optimal tracking. Validity, unlike efficiency, remains independent of the forecast. Variation-budget learning itself has established antecedents \cite{besbes}.

\subsection{Robust and adaptive replay}
A synthetic switch experiment uses singleton observations with reference marginals $(0.02,0.16)$ or the reverse, unit costs, threshold $0.2$, and a switch after 400 of 800 rounds. The nominal design has scenario log rates $0.1528303,-0.1979433$. A robust half--half design has a rationally bracketed optimum in $[0.0453722207,0.0453722210]$. The actual latent all-fail risk under independent synthetic cases is $0.0032$ in either phase. In one seeded trajectory, the final log wealth was $-23.06$ for the nominal design and $38.15$ for the robust design; historical upper bounds on a $0.001$ grid were $0.229$ and $0.135$. First historical threshold crossing occurred at rounds 15, 103 and 682 for nominal, robust and block-adaptive strategies respectively. The adaptive procedure had only 10 pilot observations per action per block of 100; it did not dominate. These are one-path illustrations, not comparative power estimates.

On the archived JudgeBench split, we used four source-family training profiles (98, 34, 59, 25 cases), mildly smoothed, and separate family holdouts (56, 22, 39, 17). With the same count-action menu and unit verifier costs, the rates below are descriptive minima and pooled means across the held-out family profiles; all are log units per verifier.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$\varepsilon$ & Nominal worst & Robust worst & Nominal pooled & Robust pooled\\
\midrule
0.05 & $-0.000660$ & $0$ & $0.001177$ & $0$\\
0.10 & $0.000567$ & $0.001433$ & $0.004946$ & $0.003701$\\
0.20 & $0.007190$ & $0.008898$ & $0.014897$ & $0.013969$\\
\bottomrule
\end{tabular}
\end{center}
Robust growth improves the worst-family holdout estimate at the two less stringent thresholds, at the cost of lower pooled rates. At $0.05$ the robust training optimum is bracketed between zero and $2.4\times10^{-14}$, yielding no useful evidence in this design. The four families are not a confidence region or a temporal drift study. No new AI calls were made; small family samples, exploratory choice and equal-cost scoring preclude claims of prospective superiority. All saved counts, scripts and exact score checks accompany the draft. The software additionally tests all 1,024 binary trajectories of a changing-risk, adaptive-score example at $\alpha=0.2$; the exact probability of any erroneous historical exclusion is $226827/1953125\simeq0.1161$, over 68 crossing paths. This finite example tests the implementation but does not replace the theorem.

\section{Continuous surveillance and certificate lifetime}\label{sec:surv}

A certificate of a historical average does not establish safety on deployment cases after a model update. We distinguish evidence of safety, insufficient evidence, and affirmative evidence of excessive risk. The first and third are statistical claims and require error control; the middle is not an alarm. Multistart e-process change detection is established \cite{edetectors}; here we study two-sided, cost-aware risk surveillance for the finite correlated-verifier kernel and a future-risk target, with an explicit familywise error budget rather than an average-run-length criterion.

\subsection{Two directions of evidence and a direct lifetime bound}
Retain the model in Section~\ref{sec:model}, assume at least one nonbad state, and put $r_t=Q_t(\one)$ for the conditional latent risk. At each round choose the common randomized observation action predictably, with two strictly positive scores $e^-_{t,a}(y)$ and $e^+_{t,a}(y)$ on the same recorded outcome. Let $f_t^\pm(x)$ be their respective latent conditional expectations. Define
\[
\begin{split}
 A_t&=\max_x f^-_t(x),\quad L_t=A_t-f^-_t(\one),\\
 B_t&=\max_{x\ne\one} f^+_t(x),\quad D_t=\max(0,f^+_t(\one)-B_t).
\end{split}
\]
Then $\E[e^-_t\mid\mathcal F_{t-1}]\le A_t-L_t r_t$ and
$\E[e^+_t\mid\mathcal F_{t-1}]\le B_t+D_t r_t$. Both envelopes are positive, and $L_t,D_t\ge0$. The second inequality follows by isolating the bad-state mass. At safety threshold $\varepsilon$ and alarm threshold $\tau\ge\varepsilon$, exact score normalizers are respectively $A_t-L_t\varepsilon$ and $B_t+D_t\tau$ over the null classes $r\ge\varepsilon$ and $r\le\tau$. No independence between agents is assumed.

Open monitoring windows predictably, at most one per round. Let $s_j$ be the start of the $j$th opened window, which may depend on the past, and allocate $\gamma_j=\alpha/[2j(j+1)]$ to each of its two directions. An alternative conservative scheme replaces $j$ by the global start time $s_j$. Within an epoch assume an externally justified bound $|r_{v+1}-r_v|\le d$ almost surely. For an evaluation at round $T\ge t\ge s_j$ in the same epoch, let $d_{i,T}=d(T-i)$; a deterministic nonuniform cumulative allowance can be used instead. Define
\[
\begin{split}
 H^-_{j,t}(u,T)&=\prod_{i=s_j}^t[A_i-L_i\max(0,u-d_{i,T})],\\
 H^+_{j,t}(u,T)&=\prod_{i=s_j}^t[B_i+D_i\min(1,u+d_{i,T})].
\end{split}
\]
Write $M_{j,t}^\pm$ for the products of observed scores in that window.

\begin{theorem}[Simultaneous future-risk exclusions and certificate lifetime]\label{thm:lease}
Except on an event of probability at most $\alpha$, all the following implications hold simultaneously for every opened window, all observation endpoints $t$, thresholds $u\in[0,1]$, and evaluation rounds $T\ge t$ within that window's epoch:
\[
 \gamma_j M^-_{j,t}\ge H^-_{j,t}(u,T)\ \Longrightarrow\ r_T<u,
 \qquad
 \gamma_j M^+_{j,t}\ge H^+_{j,t}(u,T)\ \Longrightarrow\ r_T>u .
\]
For fixed $t,u$, both candidate products are nondecreasing in $T$. Thus the largest $T$ in a proposed finite horizon for which any active window certifies $r_T<\varepsilon$ is an admissible expiration round, provided the drift assumption remains valid and the epoch has not changed. The displayed lower and upper confidence limits may be obtained by exact rational threshold search.
\end{theorem}
\begin{proof}
For each direction divide each factor by its positive envelope at the actual conditional risk; the corrected products are nonnegative supermartingales starting at one. Condition on the history immediately before a window is opened. Ville's bound controls each corrected process ever crossing $1/\gamma_j$ by $\gamma_j$, also if it is stopped or discarded. If the future risk is at least $u$, the drift assumption implies $r_i\ge\max(0,u-d_{i,T})$ for each historical round; thus the product of true upper-direction envelopes is at most $H^-_{j,t}(u,T)$. A false exclusion would force a corrected process crossing. If the future risk is at most $u$, then $r_i\le\min(1,u+d_{i,T})$ gives the same conclusion for the alarm direction. The pathwise implication holds for all thresholds and targets without a union bound over them. Sum the conditional crossing bounds over the two directions and all actual window indices, using $\sum_{j\ge1}1/[j(j+1)]=1$. Predictable openings and version resets need no extra independence; a reset discards prior windows but never restarts the global budget counter. The monotonicity follows directly from the clipping and $L_i,D_i\ge0$.
\end{proof}
The direct product criterion dominates the earlier arithmetic-mean extrapolation wherever that criterion excludes a candidate: each upper factor is at most $A_i-L_i(u-d_{i,T})$, and arithmetic--geometric mean bounds the product by the corresponding mean to the window length. Unlike the averaged bound, the direct method preserves unequal drift ages and clipping at the risk endpoints. For a finite menu the computation can be done without roots or logarithms.

The operational rule at time $t$ may certify the next case only if some active window excludes $r_{t+1}\ge\varepsilon$. It declares an alarm only if a window excludes $r_{t+1}\le\tau$; otherwise it is unverified. If both exclusions appear simultaneously, the prototype declares a conflict and withholds certification. A known version change invalidates all prior leases before using the changed system. This theorem does not detect undocumented jumps violating the assumed drift bound, or establish that any future epoch meets it. Expiration is in rounds, not wall-clock time; the mapping from validation rounds to actual deployment time and population needs independent justification. A past lease is not valid across a reset. Under an arbitrary abrupt unannounced change, identical histories may precede any current risk, so no nontrivial always-valid prospective guarantee is possible without additional assumptions.

\subsection{Choosing a common policy for certification and alarms}
Let $\mathcal S_\tau$ be the convex class of latent laws with bad mass at most $\tau$. Its vertices are the nonbad point masses and $(1-\tau)\delta_x+\tau\delta_{\one}$ for nonbad $x$. Fix alternative profiles $P^-$ (a desirable forecast) and $P^+$ (a degraded forecast), common cost shares $v_a$, and $\lambda\in(0,1)$. For separate valid score families but the same random action, the weighted objective is $\lambda G^-(P^-,d)+(1-\lambda)G^+(P^+,d)$, where each $G$ is expected log score per cost under the respective forecast.
\begin{theorem}[Common-policy dual]\label{thm:pair}
The supremum of this weighted objective is
\[
 \min_{Q^-\in\U,\ Q^+\in\mathcal S_\tau}\ 
 \max_{a\in\A}\frac{\lambda\D(P^-_a\Vert Q^-_a)+(1-\lambda)\D(P^+_a\Vert Q^+_a)}{c_a}.
\]
Any feasible pair of designs supplies a lower bound, and any pair of dual latent laws supplies an upper bound.
\end{theorem}
\begin{proof}
For fixed common policy, the two log-growth maximizations separate. The reverse-projection proof of Proposition~\ref{prop:log} applies to either null class since each is convex compact and contains a full-support law. The fixed cost-share objective becomes the minimum over the product of the two null classes of a weighted sum of divergences. Exchange max over the simplex and min over the product using continuous convex minimax after smoothing the two laws with fixed full-support members of their respective classes. The same uniform vanishing KL penalty argument as in Theorem~\ref{thm:minimax} removes smoothing. Maximizing the resulting linear function of cost shares gives the maximum over actions. Zero score factors are approached by mixing with one. Thus independent arithmetic checks bound the common-policy optimum without trusting a numerical solver.
\end{proof}
The weight expresses the relative value of certification and detection; it is not prescribed by the mathematics, and the two forecasts must be justified. The software optimizes the finite dual numerically on small menus, then rationally normalizes both scores and brackets the weighted rate. This does not imply optimal delay or choice of the weight.

\subsection{An exact information obstruction for partial audits}
Sharp cell bounds given fixed marginals are classical in contingency-table theory \cite{dobra}. The earlier identification results bound the risk compatible with partial observations. We now derive a precise safe-versus-unsafe separation criterion even when every proper labelled subset can be observed.

\begin{theorem}[The missing full-panel audit]\label{thm:parity}
Let $n\ge2$ binary agents admit all labelled $(n-1)$-subset observations, but no full-panel observation. Let $0\le s<u\le1$, and $m=2^{n-1}$. There exist a safe law $P$ with $P(\one)\le s$ and an unsafe law $Q$ with $Q(\one)\ge u$ having identical profiles on every proper subset if and only if
\[
                    m(u-s)+s\le 1 .
\]
Consequently the uniform gap between these null and alternative profile sets is strictly positive exactly when $m(u-s)+s>1$.
\end{theorem}
\begin{proof}
If all $(n-1)$-marginals agree then $h=Q-P$ satisfies $h(x)+h(x^{(i)})=0$ for every coordinate flip $i$. The hypercube is connected, so $h(x)$ equals $g=Q(\one)-P(\one)>0$ on the $m$ states of the same parity as the all-fail state and $-g$ on the other $m$. Summing $Q$ over its positive-difference class gives $1\ge mg+P(\one)=mQ(\one)-(m-1)P(\one)\ge mu-(m-1)s$.
Conversely take $g=u-s$. Place mass $g$ on each state of opposite parity for $P$ and on each state of all-fail parity for $Q$. Add to both laws a common mass $s$ at $\one$ and distribute the remaining common mass $1-mg-s$ on any nonbad state. The laws are normalized and have bad masses $s,u$. Summing their difference over any unobserved coordinate cancels, so every proper-subset marginal agrees. The positive separation statement follows from compactness of the disjoint profile sets in the finite-dimensional observation space.
\end{proof}
For example, with four agents, even observing every triple cannot universally discriminate a bad mass of at most $5\%$ from at least $15\%$: $8(0.15-0.05)+0.05=0.85$. The sharp ambiguity width without thresholds is $1/m$. The threshold-dependent criterion is stronger than quoting this width alone.

Identical observation kernels under the two iid laws imply identical distributions of stopped histories for every predictable randomized partial-only policy, including adaptive policy changes. Thus no test can have false-alarm probability at most $\alpha$ under $P$ and alarm probability at least $1-\beta$ under $Q$ if $\alpha+\beta<1$. If full audits are allowed and the inequality in Theorem~\ref{thm:parity} is strict with $s>0$, a common positive mass can be distributed across all nonbad states so both laws have full support. Then any test with those error probabilities must satisfy
\[
 \E_Q[N_{\rm full}]\ \ge\ 
 \frac{\kl(1-\beta,\alpha)}{\D(Q\Vert P)}
 \qquad (\alpha+\beta<1),
\]
where $N_{\rm full}$ is the number of complete audits up to the test's stopping time. Indeed the KL chain rule gives zero divergence for every proper-subset observation and $\D(Q\Vert P)$ for a full audit. Apply binary data processing to alarm by a truncated horizon and pass to the limit (the bound is trivial for infinite expected count). This quantifies why an occasional complete audit can be necessary; it is a lower bound for the constructed witnesses, not a universal scheduling optimum.

\subsection{Proof and software verification}
The exact surveillance monitor implements both envelopes, rational product comparisons, pre-observation randomization, bounded active window memory, and globally budgeted version resets. It requires the user to explicitly provide the drift bound. Two budget schemes use either calendar-round indices or indices of actually opened windows. Both satisfy the same summable error budget; the latter avoids wasting allocations on unopened windows. Neither achieves a uniform fixed detection delay. One exact finite test enumerates all $2^9=512$ binary paths of a deterministic changing-risk process, scanning all starts and current/next-round targets; at $\alpha=1/3$ the probability of any erroneous exclusion is $834358472311/13436928000000\simeq0.0621$ (26 paths). This tests the finite procedure, not the general theorem.

\subsection{Controlled change and archived-score stress replay}
A one-agent reduction isolates temporal validity: the true risk is $0.01$ for 220 rounds, then rises by $0.004$ per round for 200 rounds, remains $0.81$ for 180 rounds, descends symmetrically for 200 rounds and stays $0.01$ for 250 rounds. Both certification and alarm scores are fixed, $\varepsilon=0.30$, $\tau=0.40$, $\alpha=0.05$, with windows opened every 20 rounds and discarded after 180. Under the same seeded outcomes, the clock-indexed scheme first alarms after round 526 and does not recertify after recovery; the opened-index scheme first alarms after round 396 and recertifies at round 915, losing certification again at 1048. The opened-index scheme first certifies at round 15 and the last certification before the risk exceeds the safety threshold ends at round 248, when the next risk is $0.126$. Both have no erroneous next-round claim on this trajectory; the alarm can toggle even while risk is high. This is a conservative single-run demonstration, not an estimate of error frequency or power.

A separate controlled stress replay uses archived JudgeBench aggregate counts (216 training, 134 holdout cases, 11 protocols). The good training count law uses one pseudo-count per cell; the alarm forecast is this law with an artificial 40\% all-fail contamination. With sizes 1--11, thresholds $0.10$ and $0.15$, equal verifier costs and $\lambda=1/2$, the common-policy weighted optimum is bracketed by $[0.012312272095,0.012312284817]$. For practical rational computation we rounded policy/score proposals then renormalized exactly. Its checked bracket is $[0.012288046630,\allowbreak 0.012312284817]$.

The replay policy assigns probabilities $(0.249,\allowbreak 0.029,\allowbreak 0.041,\allowbreak 0.346,\allowbreak 0.335)$ to sizes $(2,3,7,8,11)$, respectively. Independent simulated holdout count draws use the unmodified empirical law ($2/134$ all-fail), a 40\% contaminated version (risk $0.409$ approximately), and the original law again. Each change is announced and the monitor is reset, preserving budget; drift zero is true within each stationary epoch in this simulation. The same observations are used for both budget schemes.
\begin{center}
\begin{tabular}{lrrr}
\toprule
Epoch & Length & Clock indices & Opened indices\\
\midrule
Clean: first certification & 300 & 73 & 73\\
Contaminated: first alarm & 250 & 91 & 41\\
Restored: first certification & 400 & none & none\\
\bottomrule
\end{tabular}
\end{center}
No incorrect status is recorded in this seeded run. In the clean first epoch 221 rounds are certified in either scheme; in the contaminated epoch 160 versus 210 rounds carry an alarm. All 400 restored rounds remain unverified, showing the operational cost of lifelong error control and weak certification information. Reset occurs before the next observation; forecasts and alpha are not re-fitted to the holdout. This is synthetic resampling from recorded outcomes with deliberate corruption, not a prospective model update or newly collected data. No claim is made of empirical superiority or a reliable time to recovery.

\section{Repeated certification: allocation of a common risk budget}\label{sec:renewal}
\subsection{Optimal finite renewal allocation for an evidence proxy}
Repeated certifications consume a common lifetime false-certification
budget. Suppose $J$ planned openings have strictly positive forecast
information rates $I_j$ and precommitted allocations $a_j>0$ with
$\sum_j a_j\le\alpha$. The following minimizes an evidence-demand proxy,
not the actual expected stopping cost (which can involve overshoots,
parallel windows, and changes in laws).
\begin{proposition}
Writing $c_j=1/I_j$ and $C=\sum_j c_j$, the unique minimizer of
$\sum_j c_j\log(1/a_j)$ is $a_j^*=\alpha c_j/C$.
\end{proposition}
\begin{proof}
Set $w_j=c_j/C$. By $\log x\le x-1$ for positive $x$,
\[
\sum_j w_j\log\frac{a_j}{\alpha w_j}
\le \sum_j\left(\frac{a_j}{\alpha}-w_j\right)\le0.
\]
The candidate attains equality, and strictness away from $x=1$
requires every $a_j=\alpha w_j$ for equality. In particular with equal
rates the optimal allocation is uniform and
$\sum_j\log(1/a_j)\ge J\log(J/\alpha)$.
\end{proof}
For indefinitely many openings, another precommitted schedule gives
each $j\in[2^b,2^{b+1})$ weight
$w_j=1/[2^b(b+1)(b+2)]$. The block mass is
$1/[(b+1)(b+2)]$; the cumulative mass through $B$ complete blocks is
$1-1/(B+1)$, hence the full sum is one. The log threshold contribution
$\log(1/w_j)=\log j+2\log\log j+O(1)$ as $j\to\infty$ compares to
$2\log j+O(1)$ for $w_j=1/[j(j+1)]$. This schedule can be less efficient
for early openings. For either finite or infinite schedules the existing
union-bound guarantee applies when the assumptions on predictable
opening, valid window factors and drift envelopes hold. For a finite
schedule exhaustion prevents further openings; forecasts must not be
retrospectively optimized with observed window outcomes. The weighted
log inequality and finite dyadic block budget are machine-checked in
\texttt{RenewalBudget.lean}; uniqueness and the asymptotic comparison
are prose arguments.

\subsection{Recorded-outcome shift replay}
Training-only selection identifies low- and high-risk groups; we resample
240 holdout cases from each of low, high, low groups, with the change
declared before the first case of each new epoch. The three protocols
share sampled actions and outcomes. This is a simulated time order using
real group outcomes, not a time series or prospective alarm trial. In
MMLU, all three schemes remain unverified at every ten-round checkpoint.
In SWE, held-out group all-failure risks are 1/14 and 15/61; none of the
schemes verifies or raises a statistical alarm in the first two epochs.
In the last low-risk epoch, first recertification is at round 230 under
telescoping opening weights, 240 under dyadic weights, and 130 with a
24-opening uniform budget. These are one-path findings, not expected
detection delays. No budget is reset upon a declared version change.

\section{Cost of maintaining certification and selecting audit panels}
\label{sec:maintenance}
We now distinguish evidence acquisition from sustained authorization.
Periodic inspection costs and scheduling have a long history in reliability
engineering \cite{schultz}; the following special model instead requires a
simultaneous statistical risk guarantee and a deterministic drift allowance.
Building on the static design objective, we now minimize the cost of a schedule satisfying explicit risk and availability requirements. Neither generic complementarity nor periodic inspection is claimed as novel. D\'eglise's controlled LLM-agent audit
\cite{deglise} provides a particularly relevant empirical motivation:
replicating critics did not eliminate some common errors. A targeted
December 30, 2026 search of indexed Hexagon works identified that
study and other related work, not an exhaustive novelty check.

\subsection{Snapshot leases and a cost--freshness tradeoff}
Let $X\in\{0,1\}^n$ be the truth-labelled failure vector on a fresh case.
For a nonempty named subset $S$ write $Y_S=\prod_{i\in S}X_i$,
$p_S(t)=\Pp_t(Y_S=1)$, $r(t)=\Pp_t(X=\one)\le p_S(t)$ and
$c_S=\sum_{i\in S}c_i>0$.
At a snapshot time $t$ acquire $m$ IID cases from the population at $t$
as an effectively instantaneous batch. Within the epoch assume
$r(t+v)\le r(t)+dv$ for $v\ge0$, with a justified deterministic $d>0$.
This is a time-unit assumption, not inferred from the snapshot.
At target risk $\varepsilon$ and intended renewal interval $h>0$,
write $u=\varepsilon-dh\in(0,1)$. Choose an integer cutoff $k$ such
that
\[
  B_{m,u}(k):=\Pp\{\Bin(m,u)\le k\}\le a.
\]
Authorize the interval $[t,t+h]$ if the batch failure count is at most
$k$; otherwise withhold. Monotonicity of the binomial lower tail in
its probability parameter yields a level-$a$ test of $p_S(t)\ge u$.
If any time in the interval has risk strictly greater than
$\varepsilon$, then $p_S(t)>u$; a false authorization is contained in
the level-$a$ event. Thus summable precommitted or predictable
allocations $a_j$ with $\sum a_j\le\alpha$ give simultaneous risk
control, including failed attempts and version resets. A forecast is
not required for this validity. It is required for an availability
prediction: if $p_S(t)\le p<u$ and $B_{m,p}(k)\ge1-b$, the probability
of authorizing this lease is at least $1-b$.
The assertions do not cover non-IID snapshot samples, nonnegligible
batch duration without a correction, unknown ground truth, a violated
drift bound, or a discontinuity inside a lease.

\begin{proposition}[A continuous sufficient-cost optimum]
\label{prop:cubic}
Fix $0\le p<\varepsilon<1$, $d,c>0$ and $a,b\in(0,1)$.
Define $M=\varepsilon-p$ and
$K=(\sqrt{\log(1/a)}+\sqrt{\log(1/b)})^2/2$.
The continuous relaxation of the Hoeffding sufficient sample-size
recipe $m\ge K/(M-dh)^2$ has unique optimal renewal interval
and minimum cost rate
\[
 h^*=\frac{M}{3d},\qquad
 \min_{0<h<M/d}\frac{cK}{h(M-dh)^2}
       =\frac{27cdK}{4M^3}.
\]
In particular, for a menu of named subsets with common $a,b,d$, the
continuous recipe selects a subset that minimizes
$c_S/(\varepsilon-p_S)^3$ over positive forecast margins.
\end{proposition}
\begin{proof}
Hoeffding's inequality under $p_S\ge u$ gives size at most $a$
for a cutoff proportion at most $u-\sqrt{\log(1/a)/(2m)}$.
Under $p_S\le p$ a cutoff proportion at least
$p+\sqrt{\log(1/b)/(2m)}$ gives power at least $1-b$.
The stated sufficient size makes these intervals intersect.
For $z=dh/M\in(0,1)$,
$4-27z(1-z)^2=(1-3z)^2(4-3z)\ge0$, with equality only at $z=1/3$.
Rescale and divide positive factors. Integer batch sizes/cutoffs are
handled below by an exact binomial check.
\end{proof}
The cube in the margin penalizes a small degradation allowance more
strongly than acquisition alone. It can select a complete audit even
if the acquisition score favored a cheaper group.
For a finite horizon $T$ a direct finite search uses $J(h)=\lceil T/h\rceil$
leases, with $a_j=\alpha/J(h)$, $b_j=\beta/J(h)$.
Minimize $J(h)c_S m$ over the specified integer batch and timing menu
subject to both binomial constraints. Conditional size bounds and a
union bound ensure no false authorization with probability at least
$1-\alpha$. Under the forecast at every snapshot, all $J$ leases pass
with probability at least $1-\beta$; no independence across snapshots
is needed for those union bounds. A per-window power of $0.9$ alone
is plainly not a $0.9$ guarantee of uninterrupted service.
The software numerically proposes cutoffs and then checks each selected
plan in exact rational arithmetic. It does not claim exhaustive exact
integer optimization when numerical proposals miss boundary cases.

\begin{proposition}[Asymptotic information criterion for fixed snapshot tests]
For a fixed $0<p<u<1$ and fixed $0<b<1$, let $m(a)$ be the minimal
fixed sample size of a possibly randomized test with size at most $a$
at $u$ and power at least $1-b$ at $p$.
As $a\downarrow0$,
\[
  \frac{m(a)}{\log(1/a)}\longrightarrow\frac{1}{\kl(p,u)}.
\]
Consequently in a finite cadence/subset menu with $0<p_S<\varepsilon-dh<1$,
the leading small-$a$ cost rate is minimized by maximizing
$h\kl(p_S,\varepsilon-dh)/c_S$.
\end{proposition}
\begin{proof}
Under the iid $p$ law the log likelihood ratio per case against $u$
converges in probability to $D=\kl(p,u)>0$.
A test accepting when the log likelihood ratio is at least
$\log(1/a)$ has size at most $a$ by change of measure; for
$m\ge\log(1/a)/(D-\eta)$ its power tends to one.
Conversely intersect any acceptance event of $p$-probability at least
$1-b$ with the log likelihood ratio at most $m(D+\eta)$;
its $p$-probability is at least $1-b-o(1)$.
Its $u$-probability is at least
$(1-b-o(1))\exp[-m(D+\eta)]$, implying the lower limit.
The sample size diverges as $a\to0$ since both Bernoulli laws have
full support. Randomized decisions can be included with independent
randomness having the same law under both hypotheses. Let $\eta\downarrow0$.
Uniform comparison over a finite menu gives the second statement.
\end{proof}
For fixed interior $p$, $M=\varepsilon-p\downarrow0$ and
$h=zM/d$, Taylor expansion gives
$\kl(p,p+M(1-z))=M^2(1-z)^2/(2p(1-p))+O(M^3)$
uniformly for $z\in[0,1]$. Thus any maximizing continuous normalized
cadence converges to $1/3$. This is an asymptotic statement for
fixed-snapshot binary tests, not the general sequential optimum.
The scalar cubic, its unique equality case, and the lease implication
are checked in Lean; the statistical synthesis and Taylor argument are
handwritten.

\paragraph{Why indefinite renewal is not free.}
For independent fresh fixed-sample tests of the same $p,u$ with power
at least $1-b$ and preallocated sizes $a_j>0$, $\sum_{j=1}^J a_j\le\alpha$,
binary data processing gives
\[
 m_j\kl(p,u)\ge (1-b)\log(1/a_j)-\log 2.
\]
Indeed if the test accepts with probabilities $q\ge1-b$ and
$v\le a_j$, its Bernoulli divergence is at least
$q\log(1/a_j)-\log 2$. By the log allocation inequality of
Section~\ref{sec:renewal},
\[
 \frac1J\sum_{j=1}^J m_j
 \ge \frac{(1-b)\log(J/\alpha)-\log 2}{\kl(p,u)} .
\]
Thus a uniform bounded sample cost per renewal cannot hold in this
restricted family at fixed nontrivial power and lifetime risk budget.
This is not a lower bound for all adaptive or evidence-reusing procedures;
it explains why a time horizon, a risk-change model and target downtime
must be specified. Section~\ref{sec:surv}'s parity obstruction also
shows when partial audits cannot replace complete ones in the unrestricted
joint-law model.

\subsection{Accelerating recertification with two precommitted looks}
For a snapshot examined at cumulative sample sizes $m<N$ and cutoffs
$k,K$, accept at the first look if $X_1\le k$, else at the second if
$X_1+X_2\le K$. Here the independent counts have sizes $m,N-m$.
The exact acceptance probability at subgroup risk $p$ is
\[
 B_{m,p}(k)+\sum_{x=k+1}^{\min(m,K)}
 \Pp_p(X_1=x) B_{N-m,p}(K-x).
\]
As an event on all $N$ potential binary draws, this acceptance event
is coordinatewise decreasing; coupling at different $p$ proves
that evaluating at $u$ controls the full null. The expected query
cost is $c_S[m+(N-m)(1-B_{m,p}(k))]$. Exact plan checks require
size at most $a$ and forecast power at least $1-b$.
This avoids invalid repeated looks at an unadjusted confidence level.
The first look can shorten the number of cases required; the actual
elapsed-time saving depends on acquisition and compute latency.

\subsection{Maintenance evaluation on recorded outcomes and fresh classifier inference}
The recorded-outcome comparison uses the training profiles and locked Spanish holdout described in Section~\ref{sec:spanish}. Here the objective is the cost of obtaining and renewing a lease, rather than the static information rate.

\begin{table}[htbp]
\centering
\caption{Maintenance snapshot proposals ($\varepsilon=.4$, $d=.002$,
$a=.005$, $b=.1$), fitted on old MMLU outcomes. Cost units are calls
per time unit, not recorded prices. Holdout power treats recorded
Spanish frequencies as IID forecasts.}
\small
\begin{tabular}{lrrrrr}
\toprule
Selection & Agents & $h$ & $m$ & Cost rate & Holdout power\\
\midrule
Acquisition-only subset & 3 & 37 & 161 & 13.054 & .5710\\
Maintenance / full & 6 & 52 & 101 & 11.654 & .8077\\
\bottomrule
\end{tabular}
\end{table}
Full audit is preferred by the maintenance criterion in this example.
The exact size/forecast-power checks are independent of the holdout:
the full plan cutoff is 18, the three-agent cutoff 37.
Both holdout powers fall below their forecast target of 90\%.
The full two-look plan (66 then 106 cases, cutoffs 8 and 19)
gives 82.09\% holdout power and 562.3 expected calls versus
606 for its fixed snapshot, a 7.2\% reduction; the three-agent
two-look plan instead costs more under the new law (501.4 vs 483).
These exploratory two-look designs were added after the main holdout
run, but fitted only from original training forecasts.
For continuous availability over 520 units, a finite-horizon
allocation $\alpha=.05,\beta=.10$ chooses ten full audits, 163
cases each, giving estimated independent-window all-pass probability
71.2\% on the opened holdout; a post-holdout illustrative three-point
forecast reserve chooses 261 cases and yields 98.9\% at higher
cost (30.12 versus 18.81 calls per time unit). The reserve is not
a calibrated confidence bound or confirmatory replication.

\paragraph{Prospective controlled classifier inference.}
As a distinct software experiment we trained six actual sklearn
classification models with distinct feature views on 800 synthetic
binary inputs and calibrated on 2,400 separate draws. We locked
selection and exact snapshot rules before drawing a new random seed
for 200 fresh trajectories of 400 time units. The ground truth was
computable; a controlled mixture with a unanimous-failure point
changed by at most $.004$ per unit. Full enumeration of the 256-input
support after lock gives base joint risk zero and peak risk $.6$.
The safety threshold is $.3$. Unit cost is a classifier prediction,
not price or latency. The same fresh batch prefixes are used at
shared audit times; an initial implementation had unequal RNG
shapes, retained in the archive and corrected using the same seed,
not treated as an independent trial.

\begin{table}[htbp]
\centering
\caption{Controlled fresh inference, 200 trajectories. Coverage is the
fraction of genuinely safe time authorized; delay is conditional on
recertification before the 400-unit horizon.}
\small
\begin{tabular}{lrrrrr}
\toprule
Strategy & Calls/time & Safe coverage & False runs & Recovered & Delay\\
\midrule
Maintenance (2 agents) & 3.900 & 42.29\% & 0 & 197 & 79.3\\
Full (6 agents) & 9.555 & 42.42\% & 0 & 200 & 94.7\\
Acquisition (1 agent) & 4.718 & 42.31\% & 0 & 199 & 79.6\\
Two-look maintenance & 4.095 & 41.67\% & 0 & 194 & 79.2\\
\bottomrule
\end{tabular}
\end{table}
The optimized two-agent policy used about 59.2\% fewer requested
predictions than full audit with similar, low safe-time coverage.
No false authorization was observed in the 200 runs for any method,
but the known controlled drift and conservative budgets heavily limit
the interpretation. There is substantial downtime; the two-look rule
did not dominate. This is a genuine prospective synthetic inference
experiment, not live LLM evaluation or evidence under arbitrary
deployment shifts. The input generator and all forecasts were
constructed by this project, not by an independent team.

\paragraph{Verification and independent review.}
A separate standard-library implementation checks 22 saved score
designs and 12 binomial plans exactly, without invoking the optimizer
or CorVerify. The maintenance Lean module checks nine scalar statements,
not all stochastic derivations. The current package has 56 passing unit
tests. The accompanying external-review package identifies the
theorems, assumptions, competing objectives, negative findings,
and a preregistration protocol for an independent reviewer to run
with live LLMs and new truth-labelled tasks. Computational checks
are not independent expert review. These recorded-data and classifier experiments made no new LLM calls. The separate local LLM pilot is documented in the appendix. No independent human reviewer has accepted these results, and no priority claim is warranted by the literature search.

\section{Availability under a finite surveillance budget}
\label{sec:availability}
The preceding snapshot scheme optimizes the cost of obtaining a lease. Its
repeated use does not necessarily maximize the fraction of operational time
covered by certification. This section studies another
finite-grid approach alongside the more general multistart e-process.
Prior work studies adaptive window selection for estimating drifting distributions from independent samples \cite{mazzetto23,mazzetto24}. Our use of a backwards ramp and a least-favorable binary law concerns a different, composite pathwise lease null. The classical likelihood-ratio principle and the underlying monotonicity arguments should not be claimed as new. The rolling approach uses only binary all-failure outcomes, but exploits their
age-specific exact distribution rather than bounding a score's expectation.
It admits a sharp finite-window test and a restricted asymptotic cost
comparison. It does not imply a globally optimal sequential control policy.

\subsection{The backwards ramp and sharp finite-window tests}
Fix a finite horizon and one prescribed audit schedule within a stable
protocol version. Audit cases are genuine fresh labelled cases; each
nonempty selected subset is chosen before observing its case. Let $s_i$
be the predetermined observation times, $Y_i$ the indicator that all
queried verifiers fail, and $q_i=\Pp(Y_i=1\mid\mathcal F_{i-1})$. The
conditional full-panel failure risk $r_{s_i}$ obeys $q_i\ge r_{s_i}$.
Assume a latent risk process, including unobserved operational times,
with the pathwise one-sided bound
\[
 r_v\le r_u+d(v-u)\quad (u\le v),\qquad d\ge0.
\]
The time-to-case mapping, within-batch conditional risk model and drift
bound are external assumptions. If several cases share the timestamp
$s$, the inequality $q_i\ge r_s$ must hold for each case conditional on
the full pre-case filtration, including preceding outcomes of that same
batch. It is not enough that each case has an unconditional marginal
risk $r_s$. Conditional independence of cases with the specified
common conditional risk (given the applicable pre-batch history and
predictable design) is one sufficient model; the lower bound itself,
not independence, is essential. Alternatively use distinct case-level
times and justify the drift bound on that finer time scale.

A certification decision at time $t$ covers a closed lease $[t,T]$ with
$T\ge t\ge\max_i s_i$. Denote the unsafe-lease event by
$H=\{\exists v\in[t,T]:r_v\ge\varepsilon\}$. On every path in $H$,
\[
  q_i\ge b_i:=\max\{0,\varepsilon-d(T-s_i)\}\qquad\text{for all }i.
\]
This implication does not condition the probabilities on the future
event $H$, an operation that could invalidate a Bernoulli argument.

\begin{theorem}[Sharp monotone lease test]\label{thm:rolling}
Let $f:\{0,1\}^m\to[0,1]$ be fixed before the observations and
coordinatewise nonincreasing. It may be a randomized acceptance
probability implemented using an independent uniform draw.
For any adapted observation process satisfying the model above, in
particular $q_i\ge r_{s_i}$ almost surely for every individual case
conditional on $\mathcal F_{i-1}$ (including earlier outcomes when several
cases share a timestamp),
\[
 \E[\ind_H f(Y_1,\ldots,Y_m)]\le
 \E[f(B_1,\ldots,B_m)],\quad B_i\ {\buildrel\mathrm{ind}\over\sim}\ \mathrm{Bern}(b_i).
\]
The bound is sharp over the model class with the closed lease endpoint:
take all agents to fail simultaneously with independent case outcomes,
and risk $r_u=(\varepsilon-d(T-u))_+$ for $u\le T$.
If there are competing information sources not included in the test,
the bound still holds for the stated filtration and predictable subset
choices, with fixed test coordinates and timestamps.
\end{theorem}
\begin{proof}
Kill the test payoff on paths at the first node with $q_i<b_i$.
Such paths cannot be in $H$, so the killed expected payoff dominates the
left side. For a history $y_{<i}$ let $V_i(y_{<i})$ denote the independent
surrogate continuation expectation obtained using the remaining
$b_j$. Monotonicity of $f$ gives
$V_{i+1}(y_{<i},0)\ge V_{i+1}(y_{<i},1)\ge0$.
Backward induction bounds the killed continuation at every node by
$V_i$: it is zero at a killed node, and otherwise, by the induction
hypothesis and $q_i\ge b_i$, it is at most
\[
 (1-q_i)V_{i+1}(y_{<i},0)+q_iV_{i+1}(y_{<i},1)
 \le (1-b_i)V_{i+1}(y_{<i},0)+b_iV_{i+1}(y_{<i},1).
\]
For filtrations containing extra information, apply the same conditional
expectation argument with histories containing that information.
The all-or-none boundary construction realizes $q_i=b_i$ regardless of
the chosen nonempty subset and $H$ occurs at $T$ surely. This proves sharpness.
\end{proof}
For contrast, if $m$ observations are identical copies of a single
Bernoulli$(b)$ failure outcome with $0<b<1$, their marginal failure
probabilities are all $b$, but the conditional lower bound fails on
the success branch. The probability of all successes is $1-b$ rather
than $(1-b)^m$. Marginal risks alone therefore do not license a
batch-level binomial calculation.
The argument works even if the unsafe event is decided by conditional
risk at a time not directly observed. It does not require independent
agents or independent observations under alternatives to the safe forecast.
For half-open integer-time leases, testing the next grid endpoint is
slightly conservative.

\begin{corollary}[Exact weighted failure count]
For deterministic integer weights $w_i\ge0$, threshold $K$ and
$T_w=\sum_i w_iY_i$, a sufficient and sharp level-$a$ deterministic
test of the closed-lease null is $T_w\le K$ whenever
\[
 \Pp\left(\sum_i w_i B_i\le K\right)\le a.
\]
If $n_j$ observations share age, weight and boundary $b_j$, the coefficients
of $\prod_j(1-b_j+b_j z^{w_j})^{n_j}$ give its exact surrogate
distribution. A rational dynamic program truncating the polynomial at
degree $K$ computes the lower-tail probability.
\end{corollary}
For a predeclared finite grid, assign budgets $a_j$ with
$\sum_j a_j\le\alpha$. Any false authorization during the horizon
is contained in the union of the false lease events; Theorem~\ref{thm:rolling}
and the union bound control it at $\alpha$, regardless of window overlap.
The same records may enter multiple tests. A reset invalidates all
pre-reset evidence and the current lease immediately. Our implementation
accepts fixed announced reset times and otherwise halts on a declared
unplanned discontinuity. A data-dependent reset, window choice, weighting,
or test schedule must be justified by a separate conditional budget
argument or simultaneous preallocation; testing multiple alternatives
and keeping the most favorable one is not licensed.

\paragraph{Optimality for a fixed binary window.}
Suppose the safe reference has independent Bernoulli failure outcomes
with known planning probabilities $0<p_i<b_i<1$ on the retained
coordinates. The likelihood ratio of this product law $P$ to the
independent boundary law $Q$ is decreasing in each outcome, and
its logarithm equals a constant minus
\[
  \sum_i Y_i\,\log\!\frac{b_i(1-p_i)}{p_i(1-b_i)}.
\]
The Neyman--Pearson test, including independent randomization at a
likelihood-ratio tie, is therefore a sharp valid monotone test by
Theorem~\ref{thm:rolling}. It maximizes forecast acceptance probability
among all tests based on the retained binary vector having uniform
level $a$ for that lease: every such test must have size at most $a$
under the attained boundary law $Q$, so the ordinary Neyman--Pearson
inequality is an upper bound and the monotone test attains it.
No optimality is claimed over full-pattern observations, adaptive
sampling costs, multiple interacting leases, or discarded coordinates.
When a forecast does not give $p_i<b_i$, our heuristic drops that
coordinate, not a proof of globally optimal omission. Floating proposed
positive log-odds weights are quantized to small nonnegative integers;
the exact lower-tail cutoff restores validity but not exact
Neyman--Pearson power optimality. Forecast errors affect power, not size.

\begin{example}[Why age weights can matter]
For three new observations with $b=7/10$ and one old observation
with $b=3/20$, take independent safe forecast $p=1/20$ on each and
$a=27/1000$. Acceptance iff the three new observations are all
successful (ignoring the old one) gives exact size $(3/10)^3=a$ and
power $(19/20)^3=0.857375$. A deterministic unweighted count cutoff
can accept only if all four succeed; its size is $0.02295$ and power
$0.81450625$. Even if randomization at the count-1 boundary spends
the remaining size, its power is less than $0.82$. The unweighted
count family therefore loses power in this illustrative fixed window.
\end{example}

\subsection{A stationary cost coefficient for dense rolling observations}
The following comparison is deliberately local and asymptotic.
Use a fixed nonempty subset with cost $c$ per case and stationary
independent safe forecast $p\in(0,\varepsilon)$ for its all-failure
outcome. Let $m=\varepsilon-p$ and $d>0$. At an audit grid with cadence
$g$, each prior batch at ages $ig$ relative to the lease endpoint
contributes a nonnegative information term
$\kl(p,\varepsilon-dig)$ when $dig<m$. We retain exactly these
informative coordinates. At case rate $\lambda$, take
$\lfloor\lambda g\rfloor$ observations per grid batch. Once the buffer
is full, the coefficient per unit case rate is
\[
 J_g=g\sum_{i\ge1:\ dig<m}\kl(p,\varepsilon-dig).
\]
For a disjoint snapshot of cadence $h$ the corresponding coefficient is
$J_{\rm snap}(h)=h\kl(p,\varepsilon-dh)$ for $0<h<m/d$.
Here $\kl$ is binary KL with natural logarithms. We compare
pointwise tests at a common size $a\downarrow0$, fixed target power
$1-\beta$ with $0<\beta<1$, and fixed admissible positive cadence.

\begin{proposition}[Ideal dense-rolling coefficient]\label{prop:rollingcoef}
For each fixed finite positive-coefficient window, the minimal case
rate $\lambda_*(a)$ among uniform-size binary lease tests with
stationary forecast power at least $1-\beta$ satisfies
\[
 \lim_{a\downarrow0}\frac{\lambda_*(a)}{\log(1/a)}=\frac1{J_g},
\]
with the analogous expression for the snapshot coefficient.
The dense-grid limit is
\[
 J_{\rm roll}=\lim_{g\downarrow0}J_g
 =\int_0^{m/d}\kl(p,\varepsilon-da)\,da.
\]
As $m\downarrow0$ with $p,d$ fixed, the ratio of the best
continuous snapshot coefficient and the dense rolling coefficient is
\[
 \frac{\sup_{0<h<m/d}J_{\rm snap}(h)}{J_{\rm roll}}
 \longrightarrow\frac49.
\]
Consequently the idealized case-rate requirement of dense rolling tests
is asymptotically $4/9$ that of optimally cadenced disjoint snapshot
tests in these successive limits.
\end{proposition}
\begin{proof}
For fixed cadence there are finitely many distinct positive-margin
Bernoulli groups. Under the product safe forecast the log likelihood
ratio $L_\lambda=\log(dP_\lambda/dQ_\lambda)$ has mean
$\lambda J_g+O(1)$ and variance $O(\lambda)$, so
$L_\lambda/\lambda\to J_g$ in probability. For each small
$\eta>0$ the likelihood-ratio threshold
$L_\lambda\ge\lambda(J_g-\eta)$ has forecast power tending to one
and surrogate size at most $\exp[-\lambda(J_g-\eta)]$ by Markov's
inequality; its monotonicity ensures uniform lease-null validity.
Conversely any acceptance probability $f$ of forecast power at least
$1-\beta$ must have, under the attained boundary law,
\[
 Q_\lambda(f)\ge
 e^{-\lambda(J_g+\eta)}\bigl(1-\beta-P_\lambda(L_\lambda>
 \lambda(J_g+\eta))\bigr).
\]
The parenthesis tends to $1-\beta>0$. Bounded $\lambda$ cannot sustain
$a\to0$ with fixed positive power since the finite Bernoulli laws
have common support. Combining these inequalities and sending
$\eta\downarrow0$ establishes the case-rate limit. The Riemann
sum for $J_g$ converges by continuity, with a zero term at the upper
endpoint. Using the fixed-$p$ Taylor expansion
$\kl(p,p+x)=x^2/(2p(1-p))+O(x^3)$ uniformly for $0\le x\le m$,
\[
 J_{\rm roll}
 =\frac{m^3}{2dp(1-p)}\left(\frac13+O(m)\right).
\]
With $z=dh/m$, uniformly in $z\in[0,1]$,
\[
 J_{\rm snap}(h)
 =\frac{m^3}{2dp(1-p)}\left(z(1-z)^2+O(m)\right).
\]
The maximum of $z(1-z)^2$ is $4/27$, attained uniquely at $z=1/3$
as shown in the previous section. Dividing the coefficients gives
the stated ratio. Multiplying both rates by the same case cost $c$
does not change it.
\end{proof}
The $55.6\%$ ideal rate reduction is not a finite-budget experiment
result. It assumes a full steady-state buffer, known constant forecast,
a fixed subset, a fixed per-test size and target power, and successive
limits (small size, then dense grid, then small margin).
For each fixed finite horizon/grid with global budget allocated evenly,
$\log(J/\alpha)/\log(1/\alpha)\to1$ as $\alpha\downarrow0$
at fixed $J$. In contrast, with fixed global $\alpha$ and horizon $T_0>0$,
a uniform union budget over $J=\lfloor T_0/g\rfloor$ leases has
$a=\alpha/J$, so $\log(1/a)\to\infty$ as $g\downarrow0$.
This divergence in required absolute rate is not merely a formal
substitution in the iterated limit: under the fixed safe law and the
attained boundary law the window KL is at most $\lambda J_g$ because
each batch contains $\lfloor\lambda g\rfloor$ cases. Binary data
processing for power at least $1-\beta$ and size at most $a<1-\beta$
therefore gives
\[
 \lambda J_g \ge \kl(1-\beta,a)
 \ge (1-\beta)\log(1/a)-\log 2.
\]
Since $J_g$ has a finite positive dense-grid limit, the rate diverges
under this joint limit. Thus the $4/9$ comparison is not a prediction
for arbitrary finite-horizon familywise budgets; no joint-limit ratio
is asserted.

\paragraph{Zero-error boundary.}
The assumption of an interior fixed $p>0$ is substantive. If $p=0$,
the safe vector is deterministically zero; the monotone test accepting
that vector with probability $1-\beta$ has surrogate size
$(1-\beta)Q(\mathbf{0})$, the smallest possible at this power.
At fixed positive-coefficient cadence, $-\log Q(\mathbf{0})=
\lambda J_g+O(1)$ as before, now with
$\kl(0,x)=-\log(1-x)=x+O(x^2)$. With $m=\varepsilon\downarrow0$,
$J_{\rm roll}=m^2/(2d)+O(m^3)$ while
$J_{\rm snap}(h)=m^2[z(1-z)+O(m)]/d$ uniformly in
$z=dh/m\in[0,1]$. The maximizer of the leading factor is $z=1/2$,
and the limiting ratio is $1/2$, not $4/9$. This separate boundary
calculation is a prose argument, not a machine-checked result.
Startup cost, persistent drift, random costs and adaptive designs
require other analysis. Lean checks the finite weighted tree inequality, the finite
pointwise and summed Neyman--Pearson inequality, and the quadratic
integral/coefficient ratio, but not the full stochastic or KL limit proof.

\subsection{Finite-budget design and recorded-data replay}
The finite search uses a horizon of 400 time units, familywise size
$0.05$, and hard caps on total unit-cost agent queries. The grid
cadences are $5,10,15,20,25,30,40,50,60$, with one best training
co-failure subset per size, at most 12 recent batches, and even
per-grid error allocation. Numerical proposals are screened by
stationary coverage including startup, and the top 12 per family
are ranked by mean expected safe-time coverage across a fixed
stable, triangle, wave and announced-reset scenario set. Five
families are compared: optimized named snapshot, equal-weight rolling,
quantized likelihood-weight rolling, full-panel snapshot, and
a restricted exponential Markov-score rolling comparator (not the
full-pattern or multistart algorithm from earlier sections).
All selected rules, including the Markov comparator, undergo exact
rational lower-tail size checks. The archived full grid screening
does not certify globally optimal design outside those proposals.
Costs include every planned batch, even when there can be no acceptance.

The controlled six-model population is reconstructed from the
controlled classifier training protocol (2,400 calibration cases); the exact
256-point truth table supplies the evaluation population. MMLU-ProX
training uses 5,658 aligned English/French records; evaluation uses
4,790 Spanish questions from the archived holdout described in Section~\ref{sec:spanish}, disjoint in source IDs
from training. These data have already been analyzed within this project,
so this is not a pristine project-wide holdout. Training parameters
are $\varepsilon=.3,d=.004$ for the controlled population and
$\varepsilon=.4,d=.002$ for MMLU-ProX. All plan files were hashed
before replay. The locally recorded protocol is not third-party
preregistration. The four controlled scenarios transform the empirical
base law by a prescribed time-dependent probability of a common
all-failure corruption. The simulator draws fresh binary counts
from these marginal empirical subset probabilities; the uniform
prefixes at equal times are coupled for comparisons. This is equivalent
in each method's marginal distribution to sampling independent
cases from the specified mixture law, not fresh LLM inference or
paired agent vectors between methods. We use 2,000 replicates per
scenario and strategy and also compute expected coverage by summing
numerical product-tail probabilities over safe operational times.
The risk model and clocks are artificial, even for the recorded benchmark.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrr}
\toprule
Population / cap & Snapshot & Equal roll & LR roll & Full & Markov \\
\midrule
Controlled / 4  &57.75&61.60&62.20&0.00&57.98\\
Controlled / 10 &70.66&68.00&68.93&59.67&57.40\\
MMLU-ProX / 4   &13.14&13.47&14.69&13.14&4.63\\
MMLU-ProX / 10  &40.31&42.46&50.18&40.31&27.14\\
SWE-bench / 4   &8.07&8.07&8.74&6.46&0.00\\
SWE-bench / 10  &28.18&28.52&30.56&18.20&7.86\\
SWE-bench / 20  &46.40&53.21&56.23&37.01&43.51\\
\bottomrule
\end{tabular}
\caption{Mean fraction (percent) of safe time certified, averaged equally
over the four admissible-drift/reset scenarios. Caps in agent calls per
unit time. Actual total queries: 1,584 versus 1,600 (MMLU cap 4);
3,984 versus 3,960 (MMLU cap 10), snapshot versus LR rolling.
The controlled cap-10 snapshot uses 4,000 versus 3,960 queries for LR rolling.
The complete method and scenario tables are included in the supplement.}
\label{tab:availability}
\end{table}
Under MMLU-ProX cap 10, likelihood rolling changes the rate from
40.31\% to 50.18\%, a 9.87-point (24.5\% relative) improvement.
It does not dominate on the controlled cap 10. Training-only selection
among these families chooses LR rolling in the other three configurations
and snapshot for controlled cap 10; this is a property of the frozen
finite menu and not a universal model-selection guarantee. Per-subject
sensitivity of the frozen MMLU plans, computing expected coverage from
each subject's empirical law, favors LR rolling in all five subjects
at cap 10, but only three at cap 4. In the triangle scenario at MMLU
cap 10, recertification occurs in 1,857/2,000 versus 1,521/2,000
replicates; the restricted mean recovery wait (censor at end of safe
period) is 154.30 versus 159.43 time units. Conditional means among
successful recoveries alone would instead favor snapshot (144.76
versus 150.32), illustrating selection bias. These are exploratory
comparisons, not evidence on actual deployment downtime.
An additional exploratory SWE-bench Verified resampling study uses eight complete protocols, 306 training and 194 test issues from the earlier task split. The same algorithm and grid were frozen before applying them to these archived test vectors; parameters are $\varepsilon=.4,d=.002$ and caps 4,10,20. At cap 20, LR rolling improves mean coverage from 46.40\% to 56.23\% at the same planned 8,000 unit-cost queries. The task split and aggregated risks had been used in prior analyses within this project; no fresh coding-agent runs or real monetary-budget validation were performed. The weighted method has one observed false-authorization run out of
2,000 in the MMLU cap-10 triangle experiment and zero in the other
main admissible scenarios. Other families also show occasional false
runs. This does not invalidate the stated $5\%$ familywise size bound
nor prove it empirically. The separate boundary-ramp scenario checks
one attained-null-shaped path, not all adaptive nulls.

\paragraph{Unannounced jumps and the impossibility of instantaneous safety.}
Without the upward drift bound, an arbitrary sudden change immediately
after an inspection is indistinguishable until further observations.
For any policy with a positive probability of an outstanding lease,
a completely unannounced jump to unsafe risk during that lease
can therefore cause false authorization with at least the probability
of that pre-jump lease: the histories up to the jump agree, and there
is no intervening observation. A monitoring strategy cannot turn
historical evidence into a uniform current guarantee against such
jumps without an additional signal or an assumption.

The main simulations include an abrupt, deliberately invalid-drift
stress trajectory at time 120; its alignment with some audit grids
is favorable and cannot be used to claim robustness. An exploratory
phase sensitivity, performed afterward without retuning, considers
all onset times 101 through 150 with a 100-unit abrupt unsafe state.
For MMLU cap 10, the analytical lower bound on any stale authorization
from the immediately prior lease is 70.8\% for the snapshot and
87.7\% for LR rolling, averaged uniformly over onset times.
The expected minimum stale authorized duration is 17.69 versus
9.59 units, respectively. Higher ordinary availability can therefore
increase the probability of being certified at an unexpected failure,
even while shorter renewal intervals reduce its duration. Known
version changes should shut down the outstanding lease immediately;
unannounced violations are outside the proved guarantee.

\paragraph{Scope of the additional checking.}
The separate standard-library recurrence independently recalculates
the selected rules using single-trial integer convolution (not
CorVerify's grouped polynomial implementation), verifies maximal
cutoffs for the exact-tail families, and verifies each policy's
finite cost and error budget. The supplemented package adds exact
probability, threshold, reset, no-skipping, and adaptive-tree
enumeration tests. The data and scripts for reproduction are archived.
The separate exact recurrence checks all 84 saved rules across 35 schedules; the current CorVerify 0.7.0 package passes 56 automated tests. This is computational cross-checking by the same project, not
independent scientific peer review.

\section{Exact adaptive audits with a hard shared budget}
\label{sec:adaptivebudget}

We now study a finite-horizon maintenance problem with a hard total
query budget. Unlike the rolling rules in Section~\ref{sec:availability},
the choice of named subset and the stopping time may depend on the
responses to the checks already performed. Our purpose is to separate
a purely mathematical safety certificate from the optimization of
anticipated availability. Both a spent audit and an unused call have
an opportunity cost. A natural finite objective is the expected
number of authorized slots under a total budget, or the smallest total
budget reaching a specified nominal availability. These are restricted
design objectives rather than a solution of all continuous-time
maintenance and change-detection problems. We use integer costs; a
different cost scale requires a conservative discretization.

\subsection{Exact rectangular-null certificate}

Each validation case supplies a latent full-panel binary error vector
$X_i$, with $r_i=\Pp(X_i=\one\mid\mathcal F_{i-1})$. A predictable
nonempty subset $S_i$ of names is queried on a \emph{new} labelled case,
and $Y_i=\prod_{j\in S_i} X_{ij}$ is observed. Its conditional
probability of one, $q_i$, satisfies $q_i\ge r_i$ without an assumption
about dependence within the case. The actual choice of $S_i$ must not
alter the latent common-case law. For multiple calls on the same case,
the following binary fresh-case argument need not hold.

An audit is a finite binary decision tree with terminal labels 0
(withhold authorization) and 1 (authorize), nonterminal labels
$(S_v,b_v)$ with $b_v\in[0,1]$, and children $v_0,v_1$.
Define the adverse conditional-probability class
$q_v\in[b_v,1]$ independently at each history $v$.
Define the recursively checked numbers
\begin{equation}
 R(v)=\begin{cases}
 0 \text{ or }1 & \text{terminal},\\
 \max\{(1-b_v)R(v_0)+b_v R(v_1),\ R(v_1)\} & \text{query},
 \end{cases}
 \label{eq:rect-rec}
\end{equation}
and the cap $C(v)=0$ at terminals, or
$C(v)=c(S_v)+\max\{C(v_0),C(v_1)\}$ otherwise. A directed acyclic graph
is allowed as a compact encoding of the unfolded tree, not as a
license to reuse samples. Node labels and costs are frozen before
starting the audit, although the realized path is not.

\begin{theorem}[Exact adaptive risk and cost]
\label{thm:rect-tree}
For an audit's root $o$, the supremum of its authorization probability
over the rectangular class is $R(o)$, and is attained by choosing
conditional probabilities among $b_v$ and 1. Its cost on every
path is at most $C(o)$. More generally for any probability law, let
$H$ be the event that the lower bounds $q_v\ge b_v$ hold at every
encountered query along the realized path. Then
$\Pp(H\cap\{\mathrm{authorize}\})\le R(o)$, regardless of the
behavior on paths outside $H$.
\end{theorem}
\begin{proof}
A terminal's contribution is its label. At a query the conditional
expectation of the two child values is affine in $q$, so its maximum
on $[b_v,1]$ is exactly the larger of its two endpoint values.
Backward induction gives the first assertion. The maximizing
endpoints, chosen recursively, define an admissible tree law.
For the more general assertion, kill probability mass at each
history where $q_v<b_v$. Each killed contribution is zero,
and a surviving contribution is bounded by the same endpoint
formula using induction and nonnegative branch weights. Thus every
killed expectation is bounded by the checked root value.
The cost bound follows by the same backward induction.
\end{proof}

For the constant boundary $b_v=\varepsilon$, the least-favorable
tree can be realized by a full-panel process putting its conditional
mass $q_v$ at $\one$ and the remaining mass at the all-zero vector:
every chosen subset then has the same Bernoulli outcome. Consequently
the bound is sharp for the model with arbitrary conditional unsafe
laws. If instead the event of interest concerns only a later unsafe
target, a justified pathwise drift bound is required to imply the
lower bounds along all paths in that event. A known target with a
fixed maximum age per query can use conservative boundaries
$b_v=\max(0,\varepsilon-d\,\mathrm{age}_v)$.
The constant-boundary implementation below requires that an unsafe
target implies risk at least $\varepsilon$ throughout the specific
audit (and the specific authorization pertains only to that target).
It does not guarantee validity through an arbitrary subsequent jump.

The second endpoint $R(v_1)$ in \eqref{eq:rect-rec} is necessary
for general adaptive policies. For example, an audit accepting only
after observing a failure has size one under the rectangular null,
not $b_v$. Simulating only the boundary Bernoulli probability can
therefore incorrectly certify a nonmonotone decision tree.

\subsection{Exact small-instance optimization}

For stationary nominal probabilities $p_S$ on new validation cases
we write the nominal utility of a tree as
$U=\Pp_p(\mathrm{authorize})-\lambda\E_p[C_{\mathrm{realized}}]$
with $\lambda\ge0$. This nominal objective is not the safety
criterion. We retain at each remaining cost $c$ the finite
Pareto frontier of pairs $(R,U)$ for all deterministic trees of
cap at most $c$. The terminals give $(0,0)$ and $(1,1)$. For every
action $S$ of cost $k\le c$ and pair of child frontier entries
$(r_0,u_0),(r_1,u_1)$ at cap $c-k$, insert
\[
 \big(\max\{(1-b)r_0+br_1,r_1\},\,
 (1-p_S)u_0+p_Su_1-\lambda k\big).
\]
Remove points weakly dominated by smaller risk and higher utility
(with at least one strict inequality). Among equal pairs keep
one witness tree. Then choose a point with $R\le\alpha$ maximizing $U$.

\begin{proposition}[Finite exact frontier]
\label{prop:frontier}
With a finite action menu, strictly positive integer costs, and
rational probabilities and penalty, this procedure computes an exact
optimum over deterministic trees satisfying the hard cap and size
constraint. Complexity can be exponential.
\end{proposition}
\begin{proof}
Every tree is either terminal or starts with one feasible action
and two smaller-cap trees. Both coordinates of the risk recurrence
are nondecreasing in the child risks, and the utility is nondecreasing
in both child utilities. Replacing a dominated child by a dominating
one cannot increase risk, reduce utility, or break the cap. Induction
therefore retains a dominating representative of every attainable
pair, with all retained pairs backed by actual trees.
\end{proof}

\paragraph{Complementarity and cost reduction.}
For a common boundary $b$, stationary nominal $p_S$ and equal
information structure (one binary all-failure outcome per fresh case),
an action of no greater cost and smaller all-failure probability
suffices to replace another at an optimal query. Indeed an
action with bad-branch utility strictly larger than its good-branch
utility is weakly dominated by executing the bad subtree immediately:
its risk is no greater than the parent's and its cap is smaller.
Otherwise the nominal mixture utility is nonincreasing in $p_S$.
The replacing action with no greater cost and smaller $p$ preserves
both child options, does not increase the parent risk, and cannot
decrease utility. Induction allows discarding dominated actions
for this stationary objective. This statement concerns the
specified binary observation, not the richer full local vector
in the general minimax information problem.
For uniform unit costs, a menu may thus contain one
training-optimal named subset per cardinality. A more expensive
agent can be preferred if its joint failure rate with the other
selected names is sufficiently lower. Correlation coefficients
alone do not characterize this criterion.

\subsection{Scalable risk-allowance lattice}

The exact frontier is useful for independent small-instance
checks, but its size is not uniformly polynomial in the cap.
For larger cases we restrict to a finite grid $G\subset[0,1]$ of
risk allowances containing zero and one. For each $(c,a)$, $a\in G$,
the lattice recursion considers the two terminals (authorization
only at allowance one) and queries with children $a_0,a_1\in G$,
subject to
\[
 a_1\le a,\qquad (1-b)a_0+ba_1\le a.
\]
The two child allowances and a feasible query of cost $k$ give
the nominal value $(1-p_S)V(c-k,a_0)+p_S V(c-k,a_1)-\lambda k$.
For given $a_1$, it suffices to use the largest feasible $a_0$
because $V$ is nondecreasing in the allowance. The implementation
uses integer lattice coordinates and exact rational inequalities
to select feasible child allowances; floating point values are
used only to rank nominal proposals. The root allowance is rounded
down to the grid. The exported DAG is rechecked using
\eqref{eq:rect-rec} in exact rational arithmetic, regardless of
the optimization result. This proves safety, not a certified
global approximation ratio or optimum outside the lattice.

\subsection{Allocation over successive certification slots}

Let $T$ slots have weights $w_t\ge0$, with a global false-
authorization allowance $\alpha$ split into deterministic or
predictable amounts $\alpha_t$ summing at most $\alpha$ on every
path. For a finite menu of independently checked trees in slot $t$,
let $L_{t,d}(h,c)$ be the nominal probability of terminal
authorization flag $h$ and cost $c$ under design $d$.
Select designs as a function of the remaining budget $B$;
only designs with checked cap at most $B$ can be selected.
With $W_{T+1}(B)=0$,
\[
 W_t(B)=\max_d \sum_{h,c}L_{t,d}(h,c)
       [w_t h+W_{t+1}(B-c)].
\]
Zero-cost withholding is included. This is the exact Bellman
recursion over the frozen finite menu and the specified stationary
nominal conditional laws in each slot. Forecast misspecification
may reduce objective performance but cannot increase the
mathematically allowed false-authorization probability:
conditioning at each new audit start and applying
Theorem~\ref{thm:rect-tree}, followed by a union bound, gives
familywise error at most $\alpha$. The pathwise cost is at most
the total budget. Both statements allow adaptive spending and
adaptively selected designs, but require the lower bounds for the
unsafe target, complete observations, and no reuse of previously
examined outcomes as fresh evidence.

For two announced consecutive slots with the same stationary
population we include rolling alternatives: select a fixed
subset and sample counts $(n_1,n_2)$ before the pair begins,
use the largest valid exact binomial cutoffs at sizes $n_1$ and
$n_1+n_2$, and spend the deterministic sum of their costs.
Both decisions are precommitted, so they may overlap without
an independence requirement between certificates; a union bound
uses each of their unconditional sizes, conditional on pair start.
A rolling pair is eligible only when its common-population
assumption is justified for both targets; knowing just the
second slot is unsafe is not sufficient if earlier data came
from a safer population. Its total cost and its conditional
nominal expected number of authorizations define an additional
action at the pair boundary. The hybrid finite-menu Bellman
recursion maximizes between this pair action and two fresh
adaptive audits, carrying realized unspent budget forward.
No new lease is enabled across a declared population or version
change. The hybrid does not yet infer undocumented regime
changes or model market prices.

One may also directly target the probability of maintaining at least
$K$ authorized slots. With $J_t(B,k)$ denoting the nominal probability
of obtaining at least $k$ further authorizations, define
$J_t(B,0)=1$, $J_{T+1}(B,k)=0$ for $k>0$, and otherwise
\[
 J_t(B,k)=\max_d \sum_{h,c}L_{t,d}(h,c)
                 J_{t+1}(B-c,\max(0,k-h)).
\]
The same finite-menu, conditional-nominal and hard-cap hypotheses
apply. The nominal chance-constrained budget question is solved by
taking the smallest $B$ such that $J_1(B,K)\ge\rho$. This does
not give a robust lower bound on availability when the nominal
law is wrong, nor does it prove the computed budget is globally
minimal over all policies. The numerical Bellman implementation
uses floating point; safety is checked exactly for each menu entry.

\subsection{An exact strict adaptation witness}

For two agents the joint error probabilities are $(13,3,3,1)/20$,
in the state order $(00,01,10,11)$. Each single-agent
error rate is $1/5$, and their simultaneous error rate is $1/20$.
Under the safety boundary $b=2/5$, size allowance $1/10$, and
unit cost per agent, Proposition~\ref{prop:frontier} gives the
complete deterministic-tree optimum on all singleton and pair
actions. Table~\ref{tab:frontier} compares it to the optimum
over all trees restricted to any one fixed subset (including
adaptive stopping). No data fitting, approximation or Monte Carlo
is involved; the rational frontier and saved tree powers are
checked by a separate implementation.

\begin{table}[htbp]
\centering
\caption{Exact strict gain from adaptive subset choice. Probability
of authorization under the specified nominal law; every checked
size is at most 0.1.}
\label{tab:frontier}
\begin{tabular}{rrrr}
\toprule
Hard cap & Best fixed-subset tree & Adaptive tree & Gain (pp)\\
\midrule
5 & 32.768\% & 32.768\% & 0.000\\
6 & 32.768\% & 38.912\% & 6.144\\
7 & 38.011\% & 51.451\% & 13.440\\
8 & 46.137\% & 61.098\% & 14.961\\
\bottomrule
\end{tabular}
\end{table}

At cap eight, the exact optimum is $190931/312500$ versus
$180224/390625$ for one fixed subset. The respective checked
worst-null sizes are $7533/78125$ and $37179/390625$.
The comparison is over deterministic policies and the all-failure
binary observations, not arbitrary randomized tests or full local
patterns. The example establishes strict possibility, not
typicality.

\subsection{Finite target-availability cost example}

Using the same nominal probabilities and safety boundary, consider
12 fresh slots, a per-slot error allowance $1/240$ (total $0.05$),
a per-slot cap of 40 unit calls, and a target of at least nine
authorizations. A finite menu uses valid fixed-size binomial,
early-stopped binomial, and lattice-designed adaptive trees (at
several caps and penalties). The chance-constrained recurrence
gives the minimum budget found on each menu for the given
nominal target probability (Table~\ref{tab:chancebudget}).
These are numerical Bellman comparisons on a constructed example,
not measured savings; all audit-size certificates are exact.

\begin{table}[htbp]
\centering
\caption{Smallest hard total call budget found for nine or more
authorizations over 12 slots, by nominal probability target.}
\label{tab:chancebudget}
\begin{tabular}{rrrrr}
\toprule
Nominal target & Full snapshot & Best snapshot & Early stop & Adaptive\\
\midrule
0.50 & 324 & 324 & 294 & 284\\
0.80 & 376 & 376 & 342 & 328\\
0.90 & 408 & 408 & 370 & 355\\
0.95 & 432 & 432 & 394 & 384\\
\bottomrule
\end{tabular}
\end{table}

At 90\% the adaptive menu reduces the planned budget by
$13.0\%$ relative to snapshots and $4.1\%$ relative to the
optimized early-stopping baseline. Under misspecified nominal
probabilities (singleton 0.25 and pair 0.10 rather than 0.20
and 0.05), the frozen policies at their respective 90\% budgets
attain only 16.2\%, 16.5\% and 14.4\%, respectively, for the
best snapshot, early-stopped and adaptive menus. The changed
law still has full-panel risk below the certification threshold:
loss of availability, not invalid statistical size. The
optimization of nominal cost cannot substitute for reliable
calibration, and the budget savings are not a robust availability
claim.

\subsection{Previously archived benchmark sensitivity}

We used the existing MMLU-ProX (six complete model protocols)
and SWE-bench Verified (eight complete protocols) aligned
outcomes and existing stable folds. For each panel and size,
the subset with smallest smoothed training all-failure rate
was retained. We compare a training-selected, early-stopped
fixed-subset binomial audit to lattice-designed policies at
hard caps 20, 40 and 60, thresholds $1/5$ and $2/5$, and
per-audit size $0.05$. The adaptive menu includes the fixed
candidate. Test powers and mean costs are computed under IID
resampling from the archived holdout empirical law, not new
model requests and not confidence intervals. These holdout
cases have already been examined in exploratory analyses within this project.

\begin{table}[htbp]
\centering
\caption{Exploratory held-out nominal authorization probabilities (\%)
for the comparator and adaptive menu; exact certificates but
estimated powers. No improvement is systematic.}
\label{tab:archived-adaptive}
\begin{tabular}{lrrrrr}
\toprule
& & \multicolumn{2}{c}{$b=0.2$} & \multicolumn{2}{c}{$b=0.4$}\\
Panel & Cap & Fixed & Adaptive & Fixed & Adaptive\\
\midrule
MMLU-ProX & 20 & 0.01 & 0.01 & 25.53 & 25.53\\
MMLU-ProX & 40 & 0.32 & 0.32 & 43.28 & 43.28\\
MMLU-ProX & 60 & 4.92 & 4.92 & 57.76 & 54.72\\
SWE-bench & 20 & 0.08 & 0.08 & 27.43 & 27.43\\
SWE-bench & 40 & 0.45 & 0.45 & 35.74 & 35.74\\
SWE-bench & 60 & 3.13 & 3.13 & 58.03 & 58.03\\
\bottomrule
\end{tabular}
\end{table}
At $b=0.4$, cap 60, MMLU-ProX gives lower holdout power and
higher mean cost for the adaptively designed tree (54.72\% and
52.88 calls, against 57.76\% and 49.68 calls), despite
its larger training objective. The corresponding SWE-bench
policy selects the fixed baseline. This is negative evidence
for generic technological superiority, and supports cautious
use of the simplest adequate policy.

\paragraph{Negative local LLM pilot.}
A frozen exploratory local study used 540 calibration and 1,440 new
test inferences on 180 and 480 procedural prompts, respectively.
The three small quantized models exhibited severe answer-position
biases and none of the 20 replay configurations authorized a slot.
All full-panel queries were actually executed; charged calls are
masked-replay accounting rather than measured compute savings.
Calibration already indicated inadequate anticipated power. The
complete protocol and results, including the negative evidence, are
preserved in the local-pilot appendix and reproducibility archive.
This is not evidence of deployment benefit.

\section{Conclusions and verification scope}
The static theory separates sharp identification of simultaneous failure from efficient evidence acquisition, with explicit structure in the homogeneous limit and quantitative finite and heterogeneous comparisons. The maintenance theory adds risk budgets, drift assumptions and the cost of renewed authorization. These are complementary questions: an acquisition-optimal policy need not minimize maintenance cost, and a valid certificate can still have low availability. The empirical comparisons, including the negative pilot, do not establish uniform technological superiority.

The shared Lean 4.19.0 / mathlib v4.19.0 project contains 210 proved declarations including helper lemmas, with no admitted proofs or user-added axioms. The supplementary CorVerify 0.7.0 package has 56 passing tests in the fresh audit. Appendix~\ref{sec:lean} explains which results are machine-checked and which remain prose proofs. The exact certificate arithmetic is distinct from general proof formalization, and neither replaces independent scientific evaluation.

\section{Limitations and research questions}

The paper concerns truth-labelled validation cases under a specified verifier protocol. Its changing-risk analysis permits nonstationarity subject to the observation and drift assumptions; it does not certify a stream of unlabelled AI outputs. In particular:
\begin{itemize}
\item If asking one verifier changes another's output or the hidden distribution itself depends on the sampled action, the common-vector experiment model may fail. Using a different verifier protocol requires recalibration.
\item The guarantee is a bound on false system-level certification, not a per-answer probability of correctness. A certificate for all-failure risk is only relevant to an operational rule for which that is the appropriate risk endpoint.
\item Anytime validity allows conditional unsafe distributions but does not permit arbitrary outcome-dependent selection, unmodelled verification-label errors, post-selection of endpoints, or inference about a different deployment distribution.
\item The homogeneous and multitype structural theorems use independent reference distributions; they do not justify assuming independence in real data. Their risk limits are taken in the order specified.
\item Numerical gaps certify optimization on a specified menu only. The count-state compression does not solve general labelled heterogeneous optimization, nor establish efficient worst-case adaptive learning.
\item JudgeBench and RewardBench are curated, and the comparisons are exploratory. Preference labels are not universally factual truth labels. Equal-cost replay ignores actual price and latency. Scenario sets are not calibrated population confidence regions; historical risk weights depend on the predictable design and pilot rounds may carry zero weight. Current risk requires an external drift bound. The rolling availability results use synthetic temporal order and drift, and the archived test datasets have been reused in exploratory analyses. A new arbitrary window after looking at outcomes is not valid at the fixed per-test level. Unexpected jumps can invalidate leases. The locally precommitted prospective pilot uses small CPU-served quantized LLMs, artificial multiple-choice tasks, and full-panel outcome collection with masked replay; it is not service deployment or real monetary-budget validation. More diverse, externally preregistered tests with fresh data, actual costs and strong baselines are needed to demonstrate deployment benefit.
\end{itemize}
Potential developments are a finite-population size-structure theorem, a heterogeneous phase diagram beyond independent reference types, adaptive queries within a case with joint cost constraints, and certified separation algorithms for large labelled panels. For applied work the local prospective pilot should be followed by a sufficiently powered external population study with competent deployed agents, comparing genuinely safe coverage and achieved certificate budgets against strong fixed and rolling baselines.

\section*{Reproducibility, attribution and access}
Thibault Mansuy initiated and directed the project, selected its objectives, made editorial and dissemination decisions, and approved the attribution and license choices. OpenAI ChatGPT generated the mathematical derivations, formalization, implementation, computational work and draft text through an AI-assisted research dialogue. Two rounds of adversarial AI review by Gemini Neon addressed the mathematical arguments, computational evidence and presentation; the reports were relayed by the author. Gemini's Lean inspections were static. These reviews are not independent human peer review, and authorship does not imply that every proof was independently reconstructed by the human contributor.

The public supplement contains the original proof and software sources, aggregate results, rational certificate checkers, pinned source provenance, and reproduction instructions. A fresh audit of the preserved working archive rebuilt Lean and checked all 210 listed declarations, reran the 56 Python tests, and reran nine numerical checkers. This verifies the specified computational objects, not every handwritten argument, novelty, or empirical generalization. For data-rights reasons, row-level JudgeBench, RewardBench and SWE-bench inputs are not redistributed; the original source revisions, available input hashes and retrieval scripts are documented. Exact arithmetic on saved aggregate results can be checked separately from reconstructing those results from source records. Some checks require lawful retrieval of the excluded inputs. The derived MMLU-ProX outcome extracts are attributed under their source CC BY 4.0 license. Original article text is offered under CC BY 4.0 and original project code under MIT, only to the extent of rights held; upstream material retains its own terms. See the accompanying notices. No model weights are distributed.

The references establish relevant antecedents. Targeted searches, including Hexagon, did not identify an exact match for the stated candidate structural results, but this is not an exhaustive novelty or priority audit. Independent expert review and prospective deployment validation remain necessary.

\clearpage
\appendix
\section{Locally precommitted prospective small-LLM study (negative pilot)}
\label{sec:live-pilot}

Unlike the archived-score replays, this experiment generates new
LLM responses. Three public, small, quantized instruction models
were chosen for CPU feasibility and different families:
Qwen 2.5 0.5B Instruct (Q4\_K\_M), SmolLM2 360M Instruct
(Q8\_0), and TinyLlama 1.1B Chat (Q4\_K\_M).
Pinned GGUF revision identifiers, hashes and llama.cpp runtime
(b13815, commit 68ce80193), exact prompts, seeds and raw results
are in the supplement. No commercial endpoint or new benchmark
provider output was used.

The locally hashed protocol prespecified three procedural,
truth-labelled English task families: extracting a value from a
short inventory, two-step arithmetic inventory update and
ordering logic. Each question used four shuffled answers
with a unique correct letter. Each model saw the same source
question in its frozen chat template, in separate contexts,
using a greedy grammar-constrained A/B/C/D response, with
no second chance or response repair. We first ran 60 calibration
cases per family ($180\times3=540$ model requests). The
fitted forecast for each named subset was its smoothed empirical
all-failure probability. The menu, complete policy, code and
analysis hashes were recorded locally before drawing new test
task seeds; see \texttt{live\_frozen.sha256}. This is
precommitment by the project itself, not third-party preregistration.

We then generated 480 distinct test prompts in twelve slots
of 40 cases, with family sequence
(lookup, lookup, arithmetic, arithmetic, ordering, ordering)
repeated twice. Full-panel inference made 1,440 new requests;
including calibration, there were 1,980 real model requests.
The full outcomes were generated once and sealed for masked
policy replay: each simulated action sees only the chosen
subset on the next new case in its slot. All other outputs
are reserved for retrospective reference-risk evaluation.
The maximum policy budget is either 240 or 480 individual calls,
with at most 40 calls per slot. The threshold is $1/5$ or $2/5$,
and each of the 12 slots in each separate comparison has size
allowance $1/240$, giving familywise allowance $0.05$ per
prespecified configuration (not a simultaneous guarantee across
all 20 configurations). Fixed snapshot, early-stopped fixed
subset, fresh adaptive tree, precommitted rolling pair, and
hybrid menus are optimized using the calibration risk forecast.
Rolling uses data only within the predeclared consecutive
same-family pair. The exact auditor verifies all selected
DAGs, binomial pair cutoffs and hard-budget entries separately.

\begin{table}[htbp]
\centering
\caption{New actual LLM responses, 160 cases per task family.
Full-panel all-failure risk and product of marginal failure rates.
The 95\% simultaneous Clopper--Pearson intervals use three-family
Bonferroni allocation under the IID generator working model.}
\label{tab:live-llm}
\begin{tabular}{lrrrr}
\toprule
Task & All fail & Observed & Indep. product & Interval\\
\midrule
Lookup & 56/160 & 35.0\% & 36.9\% & [26.2,44.6]\%\\
Arithmetic & 74/160 & 46.3\% & 41.1\% & [36.7,56.0]\%\\
Ordering & 43/160 & 26.9\% & 40.2\% & [18.9,36.1]\%\\
\bottomrule
\end{tabular}
\end{table}

The full-panel risk is 173/480 across the equally weighted
task mix. Individual error counts are 330, 370 and 357 out of
480, respectively; the corresponding accuracies are 31.25\%,
22.92\% and 25.63\%. All test responses parsed as one valid
letter. There was a severe answer-position bias: SmolLM2
returned D on 450/480 prompts, TinyLlama returned B on
477/480. These are weaknesses of the specific small-model,
quantization, prompt and constrained-decoding protocols; they
are not general-purpose model quality estimates. Dependence
can go in either direction: the arithmetic product underestimates
the observed all-failure frequency whereas the ordering product
overestimates it, partly reflecting the sharply different letter
preferences. At the $0.2$ threshold lookup and arithmetic have
intervals wholly above the boundary; at $0.4$ ordering has its
interval wholly below. The other comparisons are unresolved by
these intervals. The procedural prompts are generated from
random seeds but exact duplicates were rejected across all
sets, so unconditional IID sampling is not literally the
generation procedure. Interpret these intervals descriptively
under the generator working model, not as exact distribution-free
coverage for a production system.

\begin{table}[htbp]
\centering
\caption{All prespecified prospective masked-replay policies.
Entries are charged calls out of the total hard budget. Every
entry has zero authorizations over the 12 slots. All 1,440 test
inferences were in fact executed to collect the comparison
oracle; the table does not report actual saved inference.}
\label{tab:live-calls}
\begin{tabular}{rrrrrrr}
\toprule
Boundary & Budget & Snapshot & Early stop & Adaptive & Rolling & Hybrid\\
\midrule
0.2 & 240 & 200 & 10 & 10 & 225 & 225\\
0.2 & 480 & 200 & 10 & 10 & 450 & 450\\
0.4 & 240 & 231 & 75 & 75 & 232 & 237\\
0.4 & 480 & 396 & 75 & 75 & 354 & 321\\
\bottomrule
\end{tabular}
\end{table}

No configuration authorized any slot. Therefore none demonstrated
positive availability at its prespecified risk and cost target.
The early-stopping and adaptive menus expended fewer policy calls,
but even the calibration forecasts predicted very few authorizations
(the largest expected count across the 20 configurations was
0.327 out of 12). The fresh adaptive menu made identical
realized decisions and calls to the early-stopped comparator in
these replays. Withholding authorization in every slot is
consistent with conservative risk control but cannot establish
statistical validity empirically or technological superiority;
in particular it withholds certification even for the ordering
family that appears safer than $0.4$.
In particular, at threshold $0.4$ and per-slot allowance $1/240$, the
ordering calibration all-failure rate of $0.25$ implies that a fixed
full-panel test with 13 cases and zero permissible failures has
nominal power $(0.75)^{13}\simeq2.38\%$. Reducing to 11 cases still
passes the exact size check ($0.6^{11}\le1/240$), with power
$(0.75)^{11}\simeq4.22\%$. These examples are not upper bounds
for all randomized, adaptive, or rolling tests, but show why even
plausible safe strata were severely underpowered.
This is substantial negative evidence about the experimental
setup's power, not a failed counterexample to the mathematical
conditional-null theorem. Small model accuracy, high full-panel
risk, strict lifetime allocation, limited budgets, and choice
of a brittle constrained protocol prevent a favorable technology
comparison. There is no claim of calibration against actual
production task streams, actual monetary cost, continuous
wall-clock uptime, blind third-party oversight, or deployment.
The all-failure endpoint itself assumes an external way of
recognizing each correct answer on validation; it is not
standard ensemble voting accuracy.

The independent standard-library checker recalculates exact
worst-null sizes and hard caps of all 745 saved DAGs, all
362 rolling pair designs and 43,320 budget-table entries.
It checks the exact rational witness's 12 saved policies and
all 20 masked-replay traces against the raw model outcomes.
This is a separate implementation by the same AI-assisted
project, not an external scientific review.

\clearpage
\section{Detailed scope of machine-checked components and software}
\label{sec:lean}
The supplementary Lean project compiles with Lean 4.19.0 and pinned mathlib v4.19.0. It contains 210 proved declarations, including helper lemmas, and an audit of their axioms: the audit reports only standard Lean axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) or none. It does not use admitted proofs or \texttt{native\_decide}.

The formal results cover the finite unsafe-simplex representation in both directions, the attained worst-case score expectation and exact normalization, finite observation-kernel aggregation, projection, one-step expected wealth and finite expected-wealth induction with a Markov bound, the positive-profile KL log-growth upper bound, and explicit static moment witnesses. A finite-path first-crossing theorem additionally verifies the probability bound for crossing at any time up to an arbitrary finite horizon, given integrated conditional supermartingale inequalities on finite history cells and predictability of the prior-crossing event. They include an attaining law for the four-agent pair-count bound $1/6$, rational score validity, selected finite algebraic ingredients of the order-95 consistency obstruction, and exact rational one-step validity of the saved 139-protocol RewardBench policy at $\varepsilon=1/20$. The latter is verified on eight local states and extended to arbitrary full-panel laws by projection. It certifies the score, not its estimated empirical performance.

The phase module contains 51 declarations; the probability module contains 20. The former checks the closed-form rate $F_k$, its derivative, exact attainment and singleton-or-consecutive-pair structure of all maximizing positive sizes, local finiteness and continuity of the infinite envelope, existence of an interior global minimizer, opposite weak signs of active derivatives, derivative-balanced cost shares, and global minimization of the weighted supporting polynomial. The latter checks binomial normalization and count moments, equality of binomial-count KL with $F_k$, the supporting-plane formula, and the saddle inequalities against arbitrary finitely supported Bernoulli residual mixtures. Zero-probability cells in active groups use an explicit $+\infty$ convention; zero-share groups are ignored. In particular \texttt{scalar\_finite\_mixture\_saddle\_extended} verifies that all individual positive group sizes are bounded above by the scalar envelope at the pure saddle law and the chosen adjacent allocation attains that value against every finitely supported residual mixture.

Two modules contribute 32 declarations. The finite-panel module adds 24; the
heterogeneous bound module adds eight. The former checks
multiplicative hypergeometric domination, the actual usual count formula,
projection of an independent finite binomial residual, and the explicit
finite count-value sandwich and convergence to the minimum scalar envelope.
Its value ranges over all finite randomized size policies and all finite
residual count laws, with extended KL for active zero cells. The latter
checks the product domination and joint log bound, preservation under
mixing/contamination and the KL smoothing and tail-floor inequalities.
The drift-risk module adds 12 declarations, checking the affine conditional-score envelope, dilution, product bound, finite-path historical crossing given integrated conditional wealth inequalities, and current-risk extrapolation under a drift bound. The robust-forecast module adds four declarations, checking the Lipschitz transfer of forecast error, the finite mixture identity, and the zero-growth obstruction. The general robust minimax theorem, infinite-horizon confidence-sequence synthesis, and block tracking regret bound are handwritten. The surveillance module adds 15 declarations: the alarm expectation envelope, two-sided direct future-product bounds and crossing implications, expiration monotonicity, comparison with the arithmetic-mean envelope, start-budget telescoping and a finite union bound, and the finite mass-budget inequalities underlying the parity obstruction. The renewal-budget module adds four declarations (weighted log inequality and finite dyadic block budget). The maintenance module adds nine declarations checking the cubic freshness bound and equality, scaled form, lease inequality and weighted monotone mixture inequalities. The availability module adds eleven declarations, including finite killed-tree domination for monotone weighted count tests, an attained boundary calculation, finite Neyman--Pearson inequalities and the local quadratic integral ratio. Its full probability interpretation, KL asymptotics and finite-budget design search remain unformalized. The adaptive-budget module adds ten declarations (rectangular endpoint bound and attainment, finite killed-tree domination, hard path cost, allowance and Pareto monotonicity, nominal action dominance and budget arithmetic). The exact frontier algorithm, nominal shared-budget and chance-availability recursions, stochastic interpretation, and empirical experiment are not formalized. The full infinitely indexed surveillance theorem, common-policy dual, hypercube parity argument and stopped KL lower bound remain handwritten. Full finite-panel labelled permutation symmetrization and the interpretation
of the sampling kernel as a random subset remain prose. The general-measure
representation, heterogeneous minimax/compactness and final $O(\log N/N)$
asymptotic synthesis, stronger continuous unimodality/stringent-risk expansion,
LP strong duality, general KL minimax/reverse projection, infinite-horizon
stochastic stopping and adaptive cost optimality, and the heterogeneous
structural obstruction remain outside the checked scope. The Lean build and
axiom logs and a precise scope statement accompany the source. Machine checking
is not independent evaluation of the prose proofs, novelty or applicability.

\paragraph{Software and audit files.}
The supplementary Python package is CorVerify 0.7.0. Its fresh test log records 56 passing automated tests. The fresh Lean build and axiom logs document the precise scope of the accompanying formalization; the prose results outside that scope are not claimed as machine-checked. The exact numerical checkers establish the stated certificate inequalities, not correctness of every implementation path or statistical validity beyond the model assumptions. The supplementary directory contains the scripts, retained data and aggregate results, pinned source provenance, reproducibility instructions and audit notes. Some withheld source inputs must be retrieved separately as documented.

\end{document}